\documentclass[12pt,oneside,openany]{book}
\usepackage[paperwidth=6.5in,paperheight=9.5in,inner=.79in,outer=.79in,top=.93in,bottom=.9in,headheight=16pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,array,tikz,fancyhdr}
\definecolor{sea}{HTML}{006C70}
\definecolor{rust}{HTML}{AD4825}
\definecolor{navy}{HTML}{15334B}
\usepackage[colorlinks,allcolors=sea,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Ayu Tukimiya},pdftitle={Sharp Mixing Times for Markov Basis Walks on Integer Fibers}}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb Z_{\ge0}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathcal E}
\newcommand{\V}{\operatorname{Var}}
\newcommand{\D}{\operatorname{diam}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\mix}{t_{\mathrm{mix}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert_\infty}

\newcommand{\fig}[2]{\begin{center}\begin{minipage}{\linewidth}\centering #1\par\smallskip\begin{minipage}{.97\linewidth}\small\color{navy}\refstepcounter{figure}\textbf{Figure \thefigure.} #2\end{minipage}\end{minipage}\end{center}}
\newcommand{\tab}[2]{\begin{center}\begin{minipage}{\linewidth}\centering \small\renewcommand{\arraystretch}{1.2}#1\par\smallskip\begin{minipage}{.97\linewidth}\refstepcounter{table}\textbf{Table \thetable.} #2\end{minipage}\end{minipage}\end{center}}
\makeatletter
\let\originalchapterhead\@makechapterhead
\newcommand{\division}[2]{%
  \clearpage\refstepcounter{part}\phantomsection
  \addcontentsline{toc}{part}{Part #1. #2}%
  \def\@makechapterhead##1{%
    {\noindent\color{sea}\large\bfseries Part #1\quad #2\par\smallskip
    \hrule\vspace{16pt}}
    {\noindent\large\bfseries Chapter \thechapter\par\medskip
    \noindent\huge\bfseries ##1\par\bigskip}
    \global\let\@makechapterhead\originalchapterhead}}
\renewcommand*\l@part[2]{\par\vskip3pt{\noindent\color{sea}\bfseries #1\par}\nobreak}
\makeatother
\begin{document}
\raggedbottom
\thispagestyle{plain}
\begin{center}
{\large\bfseries Sharp Mixing Times for\\Markov Basis Walks on Integer Fibers\par}
\smallskip Ayu Tukimiya\par
\end{center}
\noindent\textbf{Abstract.}
Fix an integer matrix and a finite set of moves. On each finite, connected nonnegative integer fiber, we study the uniform walk that proposes a signed move and rejects infeasible steps. If $D$ is the largest coordinate range, the relaxation time is $\Theta(D^2)$ and the worst-case total variation mixing time is $\Theta(D^2\log(1/\eps))$ as $D$ grows, uniformly for $0<\eps\le1/4$. The constants are independent of the right hand side. Applications include contingency tables, balanced binary designs and integer flows.

\par\medskip
\noindent{\large\bfseries Contents}\par\smallskip
\begingroup
\makeatletter
\footnotesize\linespread{.96}\selectfont
\renewcommand*\l@chapter{\@dottedtocline{0}{0pt}{1.9em}}
\@starttoc{toc}
\makeatother
\endgroup
\division{I}{Results and applications}
\chapter{The question of scale}
\section{From connectivity to a time estimate}
Suppose the margins of a nonnegative table are known. A legal operation adds one to two opposite corners of a rectangle and subtracts one from the other corners. The margins stay fixed. Repeating legal operations connects all tables with those margins. How many random attempts are needed before even the least favorable starting table has almost lost its influence?

There are three natural answers one might try to use. The first is the total number of observations. The second is the number of possible tables. The third is a distance within the set of tables. They can grow at very different rates.

For instance, every table with two rows of sum $n$ and two columns of sum $n$ has the form
\[
\begin{pmatrix}j&n-j\\n-j&j\end{pmatrix},
\qquad 0\le j\le n.
\]
The process moves on an interval. Its typical displacement after $t$ steps is of size $\sqrt t$ until the ends matter. A time of order $n^2$ is natural. The question is whether this argument survives high-dimensional constraints, corners and thin regions, and a list of moves that may omit all the obvious unit steps.

\section{A general fiber}
Fix $A\in\Z^{p\times m}$. Write
\[
 F_b=\{x\in\N^m:Ax=b\},\qquad M_b=|F_b|.
\]
The columns of $A$ are labeled. Two distinct vectors count as two states even if interchanging equal columns takes one vector to the other. We discard empty fibers and consider only finite fibers.

A move is a nonzero element of $\ker_{\Z} A$. Fix a nonempty finite set $B$ of moves with no pair $g,-g$ represented twice. Its signed version is $B^\pm=B\cup(-B)$. Write $s=|B|$. An edge joins $x$ and $y$ exactly when $y-x\in B^\pm$. Denote this graph by $G_b$ and its shortest path distance by $d_b$.

A Markov basis connects every fiber. A collection of observed right hand sides may have a smaller connecting set. This distinction is central to the examples on experimental designs and it is also useful when the constraints force some cells to be zero.

\paragraph{Scope of the hypotheses.}
All estimates below for individual fibers apply on the collection
\[
 \mathcal C(A,B)=\{b: 1<M_b<\infty,\ G_b\text{ connected}\}.
\]
No assumptions on the order, density or growth rate of the right hand sides in this collection are required.
Singletons have mixing time zero.

\section{The transition rule}
With $F=F_b$, our principal kernel is
\[
 P(x,y)=\begin{cases}
 1/(4s)&y-x\in B^\pm,\\
 1-\deg(x)/(4s)&y=x,\\
 0&\text{otherwise}.
 \end{cases}
\]
Equivalently $P=(I+K)/2$, where $K$ chooses one signed proposal uniformly and rejects it if any coordinate becomes negative. There is no second draw on rejection. The cost of finding a legal move is therefore included in the number of attempts.

Both kernels are symmetric. If $x\ne y$ are adjacent, the reverse move is offered with precisely the same probability. Thus $\pi(x)=1/M_b$ is stationary. Connectivity gives uniqueness. The additional holding makes all eigenvalues of $P$ nonnegative.

\fig{\begin{tikzpicture}[scale=.95]
\foreach \i in {0,...,4}{
\fill[navy] (2*\i,0) circle(2.5pt);
\node[below] at (2*\i,-.12) {$\i$};
\draw[sea,->] (2*\i-.1,.07) arc (210:-30:.32);
}
\foreach \i in {0,...,3}{\draw[sea,<->] (2*\i+.12,0)--++(1.76,0) node[midway,below] {$\frac14$};}
\foreach \i/\a in {0/3,1/2,2/2,3/2,4/3}
\node at (2*\i,1.1) {$\frac{\a}{4}$};
\end{tikzpicture}}{The five tables with all margins equal to four and one move direction. At the ends, half the active proposals are rejected.}

\section{Three descriptions of size}
For a fixed fiber write
\[
 D=\max_{x,y\in F}\norm{x-y},\quad
 R=\max_{x,y\in F}d_b(x,y),\quad M=|F|.
\]
The letter $R$ always denotes graph diameter in the general argument. Coordinate extrema are denoted by $l_i,u_i$. Then
\[
 D=\max_{1\le i\le m}(u_i-l_i).
\]
Different coordinates may achieve their extrema on unrelated states. Finding a table that simultaneously maximizes all coordinates is unnecessary.

\tab{\begin{tabular}{lll}\toprule
Symbol&Meaning&Access\\\midrule
$D$&largest coordinate width&optimization\\
$R$&longest shortest path&graph distances\\
$M$&number of states&counting\\
$N$&size parameter&model dependent\\
$q$&dimension of the real kernel&linear algebra\\
\bottomrule\end{tabular}}{The row labeled $N$ has no role in the general theorem. For example, an added forced coordinate may enlarge a total arbitrarily.}

In addition to the intrinsic dimension $q=m-\operatorname{rank}A$, a particular slice has a real affine dimension and the integer points have an affine dimension of their own. Either may be smaller than $q$. No lower bound on the fraction of the ambient dimension occupied by a slice enters the proof.

\section{Precision and time}
For two laws on the same finite set put
\[
 \|\mu-\nu\|_{\tv}=\tfrac12\sum_x|\mu(x)-\nu(x)|
 =\max_{S\subset F}|\mu(S)-\nu(S)|.
\]
Write
\[
 d_P(t)=\max_x\|P^t(x,\cdot)-\pi\|_{\tv},
 \quad \mix(\eps)=\min\{t:d_P(t)\le\eps\}.
\]
Time is integral, and all logarithms are natural. When no threshold is shown we mean $1/4$. Contraction of total variation makes the distance nonincreasing. A bound uniform over starting points also applies to every random start by convexity.

Let $1=\lambda_1>\lambda_2\ge\cdots\ge\lambda_M\ge0$ be the eigenvalues of $P$. Define
\[
 \gamma=1-\lambda_2,\qquad t_{\rm rel}=\gamma^{-1}.
\]
The gap describes the slowest exponential mode. A point mass can excite many modes at once. Controlling the time required to suppress their combined contribution is a separate problem.

For quantities $X,Y$ we write $X\lesssim Y$ if $X\le CY$ with $C$ depending only on $A,B$, unless other dependencies are displayed. The notation $X\asymp Y$ includes the reverse inequality. All constants are independent of $b$. This convention includes sequences on which the relative coordinate widths tend to zero.

\chapter{Main theorems}
\section{The time scale}
\begin{theorem}[Uniform mixing estimates]\label{th:main}
Fix $A,B$ as above. There are positive constants $c,C,D_0$, depending only on $A,B$, such that on $\mathcal C(A,B)$
\[
 cD^{-2}\le \gamma\le CD^{-2}.
\]
Whenever $D\ge D_0$ and $0<\eps\le1/4$,
\[
 cD^2\log(1/\eps)\le\mix(\eps)
 \le CD^2\log(1/\eps).
\]
At threshold $1/4$ the two-sided bound by multiples of $D^2$ holds on every fiber in the collection.
\end{theorem}

The lower cutoff $D_0$ in the variable-precision assertion avoids special finite kernels in estimates involving $-\log\lambda_2$. For fixed precision a nontrivial fiber always needs at least one step. Constants can absorb any bounded range of widths.

The proof occupies Chapters~10--17. Its only finiteness input from algebra is the finiteness of certain minimal elements of subsets of $\N^m$. It uses neither a bound on the Markov degree in a growing family nor a prescribed system of facet normals in reduced coordinates.

\section{A more local statement}
Let $Q(x,r)=\{y:d_b(x,y)\le r\}$ and $V(x,r)=|Q(x,r)|$. Use counting measure. For a set $S$ write
\[
 f_S=\frac1{|S|}\sum_{z\in S}f(z),\qquad
 \E_S(f)=\frac12\sum_{u,v\in S}P(u,v)(f(u)-f(v))^2.
\]
Only edges with both endpoints in $S$ contribute.

\begin{theorem}[Uniform geometry]\label{th:geo}
There exist $H,C_V,C_P<\infty$ depending only on $A,B$ such that, with $L=\max_{g\in B}\norm g$,
\[
 \frac{\norm{x-y}}L\le d_b(x,y)\le H\norm{x-y}.
\]
For every $x$ and $r>0$ one has
\[
 V(x,2r)\le C_V V(x,r)
\]
and, writing $Q=Q(x,r)$,
\[
 \sum_{z\in Q}|f(z)-f_Q|^2
 \le C_P r^2\E_{Q(x,2r)}(f).
\]
\end{theorem}

Distance comparison alone would allow paths through a single narrow passage. Our proof controls how many paths can use an edge at a specified fraction of their length. This additional control gives the local variance inequality.

\section{Pointwise probabilities}
\begin{corollary}[Gaussian bounds]\label{co:heat}
There exist $c,C>0$ depending only on $A,B$ such that for $t\ge\max(1,d_b(x,y))$,
\begin{align*}
 P^t(x,y)&\ge \frac c{V(x,\sqrt t)}
       \exp\{-Cd_b(x,y)^2/t\},\\
 P^t(x,y)&\le \frac C{V(x,\sqrt t)}
       \exp\{-cd_b(x,y)^2/t\}.
\end{align*}
\end{corollary}

This is an application of Delmotte's heat kernel theorem \cite{del}. The diagonal probability at time $t$ is of order the reciprocal of the number of states accessible within distance $\sqrt t$. At times of order $R^2$ the entire graph contributes. For $t<d_b(x,y)$ the transition probability is exactly zero.

An advantage of retaining $V$ in the formula is that a long strip can behave like a plane at one scale and like an interval at another. A fixed power of $r$ need not approximate the ball volume over its entire range. A second proof of the mixing upper bound below avoids the heat kernel theorem completely.

\section{Rejection without added holding}
\begin{theorem}[Original rejection kernel]\label{th:raw}
Let $K=2P-I$, and write $\rho(K)$ for the maximum absolute value of its eigenvalues on mean-zero functions. Then
\[
 1-\rho(K)\asymp D^{-2}.
\]
The conclusion of Theorem~\ref{th:main} about mixing times holds also for $K$, with its own constants.
\end{theorem}

The negative spectrum requires an argument. A rejection at one endpoint of a long line is enough to break periodicity, but this qualitative observation does not quantify the remaining oscillation. We bound it by decomposing the graph into paths parallel to one move. The same paths furnish a useful check on the effect of boundary holding.

\begin{corollary}[Fixed proposal weights]
The conclusions about orders of mixing and relaxation remain valid if each direction has a fixed positive probability and the two signs are equally likely. The constants may depend on the smallest probability.
\end{corollary}

There is no uniformity as a proposal probability tends to zero. A move needed to leave a particular subset may become arbitrarily unlikely. Likewise, choosing only among feasible neighbors changes the measure unless one adds a correction. We distinguish these conventions in Chapter~24.
\section{Lean 4 formalization}
The \href{https://github.com/satoof2/sharp-mixing-integer-fibers/tree/main/lean}{Lean 4 repository and theorem guide} provide the source files and build instructions. In the \texttt{FiberMix} namespace, \texttt{main} treats the half-lazy walk $P$ of Theorem~\ref{th:main}, and \texttt{raw} treats the rejection walk $K$ of Theorem~\ref{th:raw}. The declaration \texttt{weighted} covers fixed proposal weights.

To inspect the hypotheses of the two mixing theorems, run the following commands in a Lean file in the repository's \texttt{lean} directory after building the project.
\begin{verbatim}
import FiberMix
#check @FiberMix.main
#check @FiberMix.raw
\end{verbatim}
The guide also lists the declarations for the applications in Part~I, including contingency tables, orthogonal arrays and network flows.

\chapter{Consequences for fixed moves}
\section{Changing a basis}
\begin{corollary}\label{co:basis}
Let $B_1,B_2$ be fixed lists that connect the same collection of fibers. Their mixing times are comparable throughout that collection at fixed precision, and uniformly for $0<\eps\le1/4$ at sufficiently large width.
\end{corollary}
The comparison constants may depend on both lists. See Section~\ref{sec:conseq} for the proof.

A reduced Gr\"obner basis of the toric ideal, a Graver basis, and a minimal Markov basis can have very different numbers of elements. Each gives a fixed list for a fixed matrix. When interpreted with our symmetric proposal rule they have the same growth order. This statement leaves room for large differences in the time per proposal and in the multiplicative constants. The assertion would have a different meaning if one followed only the decreasing orientation of a term order. That walk lacks the symmetry used here.

For testing a proposed reduction of a basis, the critical question is therefore whether paths remain available throughout the family of interest. Once this is known, a new mixing argument for each subfamily is unnecessary.

\section{Size alone gives a range}
\begin{corollary}\label{co:size}
Put $q=m-\operatorname{rank} A$. For nontrivial fibers,
\[
 M^{2/q}\lesssim \mix(1/4)\lesssim M^2.
\]
For every fixed positive $q$ there is a single choice of $A,B$ realizing both orders on different sequences.
\end{corollary}

The exponent $2/q$ also applies with the dimension of the affine span of the integer states in place of $q$.

\section{Sharpness with identical cardinality}
Two rectangular grids with the same number of states can realize very different mixing times. The construction in Part II realizes both extremes of Corollary~\ref{co:size} with the same matrix and move list.

\fig{\begin{tikzpicture}[scale=.43]
\foreach \x in {0,...,5}\foreach \y in {0,...,5}
\fill[sea] (\x,\y) circle(2.2pt);
\foreach \x in {0,...,17}\foreach \y in {0,1}
\fill[rust] (\x,\y-4) circle(2.2pt);
\node[anchor=west] at (7,2.5) {$6\times6,\ D=5$};
\node at (8.5,-5.6) {$18\times2,\ D=17$};
\end{tikzpicture}}{Two fibers with the same matrix, two directions, and 36 states. The width of the long rectangle exceeds that of the square by a factor of $17/5$.}

Every intermediate exponent between $2/q$ and $2$ can also occur.

\section{No total variation cutoff}
Consider a sequence with $D\to\infty$. A cutoff would mean that, for every pair of fixed thresholds $0<a<b<1$, the ratio $\mix(a)/\mix(b)$ tends to one.

\begin{corollary}
No such sequence exhibits total variation cutoff for either kernel.
\end{corollary}

The transition from large to small total variation distance cannot be confined to a window of negligible relative width.

This conclusion concerns a family and fixed choices of the two thresholds. It does not assert the existence of a limiting distance curve. Even alternating between two different shapes can prevent the convergence of rescaled curves.

\section{A scale for dilations}
Let $b_0$ be integral and
\[
 \mathcal P=\{u\in\R^m:u\ge0,\ Au=b_0\}
\]
be bounded and of positive dimension. Consider every feasible positive integer $N$ for which the fiber at $Nb_0$ is connected. Then
\[
 D_{Nb_0}\asymp N,\qquad
 \mix(\eps)\asymp N^2\log(1/\eps),
\]
where constants may also depend on the slice. No assumption that all its vertices are integral is needed.

If the dimension of $\mathcal P$ is $r$, the number of states is of order $N^r$ along these indices. Hence the smallest exponent in Corollary~\ref{co:size} is realized with $r$ in place of the ambient kernel dimension. We give a lattice argument in Chapter~18.

\tab{\begin{tabular}{ccc}\toprule
$r$ & states & time in terms of states\\\midrule
1 &$\Theta(N)$&$\Theta(M^2)$\\
2 &$\Theta(N^2)$&$\Theta(M)$\\
3 &$\Theta(N^3)$&$\Theta(M^{2/3})$\\
5 &$\Theta(N^5)$&$\Theta(M^{2/5})$\\
8 &$\Theta(N^8)$&$\Theta(M^{1/4})$\\
\bottomrule\end{tabular}}{One width scale and five different relations to the size of the state space. The precision is fixed.}

\chapter{Earlier results and distinctions}
\section{Contingency tables}
The fundamental theorem of Diaconis and Sturmfels \cite{ds} converts generation of a toric ideal by binomials into connectivity of every nonnegative integer fiber. It solves the choice of a universal move list at an algebraic level. The convergence question appears explicitly in Section 2.3 of the same paper.

Their statement of a theorem of Diaconis and Saloff-Coste gives exponential upper and lower estimates in time divided by squared graph diameter for fixed table dimensions. The constants can depend on the two dimensions but are independent of the positive margins. We use the published statement on pages 373--374 as our source. Chung, Graham and Yau \cite{cgy} also describe this result in their discussion of tables.

For ordinary rectangular unit moves, the theorem here recovers the diameter scale. The main issue in passing to general fibers is that an elementary coordinate move in reduced lattice coordinates may have no counterpart in the allowed list. A second issue is that shrinking a pair of states by their common part can lead to a right hand side on which the chosen list fails to connect.

\section{Expansion and the size parameter}
Windisch \cite{win} studies the fiber walk with a loop for each attempted move that leaves the fiber. Theorem 1.1 of that work gives nonexpansion for dominated sequences and failure of rapid mixing under an additional growth condition. In that terminology the spectral test uses the largest absolute nonconstant eigenvalue. The comparison scale is a polynomial in $\log M$.

For the original rejection kernel the estimate here is $1-\rho(K)\lesssim M^{-2/q}$. Unbounded state counts alone suffice to exclude both expansion and rapid mixing in this sense.

A time polynomial in a dilation parameter can therefore fail the rapid mixing criterion in \cite{win}. For a path with $M$ points a walk taking order $M^2$ steps is the simplest instance.

\section{Norm comparison}
Stanley and Windisch \cite{sw}, Proposition 3.7, show that Markov bases for a fixed matrix are norm-like on the corresponding family of fibers. Their argument replaces each conformal primitive displacement by a path obtained on a small right hand side.

Theorem~\ref{th:geo} contains this comparison for the ordinary unit-step graph. Our proof stores a finite list of possible starting configurations for each short displacement. This modification permits a connected family selected after the move list is specified. It also permits control of the distance from the real segment along the path.

The distinction from a heat bath matters even for one-dimensional fibers. If the chosen direction spans the entire fiber and an update draws uniformly over all allowable multiples of that direction, the first update produces exactly the stationary distribution. With a single unit proposal the time instead grows quadratically in the interval length. The heat-bath conclusions of \cite{sw} address that different transition rule.

\section{Convex lattice sets}
Diaconis and Saloff-Coste \cite{nash} study nearest-neighbor walks on lattice sets and discuss the difficulties with convex sections in dimension at least three. Vir\'ag \cite{virag} gives a quadratic upper bound for a class of lattice-convex sets. For precision we use the description in Diaconis, Houston-Edwards and Saloff-Coste \cite{dhs}, in the discussion following Figure 2.2. The lattice neighborhood there is of the form
\[
 U=\{z\in\Z^q:\operatorname{dist}_\infty(z,C)\le1/2\}
\]
for a convex $C$. A distinguishing property is the availability of nearest-neighbor paths of ambient lattice length.

Our state sets have a different presentation. Choose an integer lattice basis $T$ of $\ker_{\Z}A$ and one state $x_0$. The coordinates $x=x_0+Tz$ satisfy
\[
 z\in\Z^q,\qquad Tz\ge -x_0.
\]
Even changing $T$ can fail to provide connected coordinate-neighbor graphs. Chapter~11 gives an explicit lattice-index obstruction. This excludes a direct identification of the two walks by a basis change. It leaves open comparisons that enlarge a domain and transfer analytic bounds. We do not rely on any particular boundary convention in \cite{virag}.

\section{Where the analysis enters}
General estimates on weighted graphs link doubling, local variance inequalities and heat kernels \cite{del}. Once the hypotheses have uniform constants, the passage to diffusive time is well understood. In a family of fibers the constants must be independent of each new right hand side. Obtaining those constants from a fixed list of integer moves is the main task of the geometric argument.

\tab{\begin{tabular}{@{}p{.31\linewidth}p{.60\linewidth}@{}}\toprule
Source&Connection to the present argument\\\midrule
Diaconis and Sturmfels \cite{ds}&Connectivity for all margins and the quoted diameter estimate for two-way tables.\\
Vir\'ag \cite{virag}&Quadratic convergence for a class with lattice convexity.\\
Windisch \cite{win}&Negative expansion and rapid mixing conclusions.\\
Stanley and Windisch \cite{sw}&Norm comparison for a universal move list.\\
Delmotte \cite{del}&Passage from local geometry to Gaussian estimates.\\
\bottomrule\end{tabular}}{The hypotheses used at different stages. The main mixing proof below is independent of the heat kernel implication.}

A useful way to read the results is to ask what data remain after $A$ and $B$ are chosen. The upper bound needs a single number $D$. The proofs are uniform even when the fiber moves through different faces of the cone of feasible right hand sides. They do not supply a dimension-free numerical bound on the cost of reaching stationarity.

\chapter{Two-way tables}
\section{The margin formula}
Let $I,J\ge2$ be fixed. Nonnegative integer margins $r_i,c_j$ have common total $N$. Write $r_*=\max_i r_i$ and $c_*=\max_j c_j$. Each proposal adds the signed rectangle
\[
 (e_i-e_k)(e_j-e_l)^\top,\quad i<k,\ j<l,
\]
to the current table. The two pairs are chosen uniformly and independently. All $IJ$ cells are available.

For fixed dimensions and positive margins, Diaconis and Saloff-Coste already obtained a quadratic time scale in the switch-graph diameter, as recorded in Section 2.3 of \cite{ds}. The cell ranges also have a classical description through the Fr\'echet bounds surveyed by Fienberg \cite{fienberg}. Combining these facts with the elementary distance comparison in Chapter~19 gives the following useful way to read the time scale directly from the margins.

\begin{corollary}\label{co:two}
For the uniform unit-switch walk the maximum coordinate width is
\[
 W=\min\{r_*,c_*,N-r_*,N-c_*\}.
\]
On every nontrivial fiber,
\[
 \mix(1/4)\asymp_{I,J} W^2.
\]
\end{corollary}

Theorem~\ref{th:main} gives the same order directly and allows zero margins. For the triangular and hexagonal examples below, the quadratic order is already covered by the earlier table theorem. The formula is especially useful when the margins are so uneven that estimating the width by the total loses powers of the parameter.

\section{A large forced cell}
Consider identical row and column margins $(H,n,n)$ with $H\ge2n$. The upper left entry lies in $[H-2n,H]$. The rest of the row and column can absorb at most $2n$ units. Increasing $H$ further translates the fiber without changing the proposals.

\fig{\begin{tikzpicture}[scale=.92]
\foreach \i in {0,1,2}\foreach \j in {0,1,2}{
\fill[sea!9] (\i*1.9,-\j) rectangle ++(1.85,-.95);
\node at (\i*1.9+.925,-\j-.48) {$[0,n]$};}
\fill[rust!18] (0,0) rectangle (1.85,-.95);
\node at (.925,-.48) {$\scriptstyle[H-2n,H]$};
\foreach \i/\a in {0/H,1/n,2/n}{
\node at (\i*1.9+.925,.45) {$\a$};
\node at (6.15,-\i-.48) {$\a$};}
\end{tikzpicture}}{Cellwise ranges for a large first margin. The endpoints in different cells need not occur together. The width is $2n$.}

\tab{\begin{tabular}{lll}\toprule
$H$ & total & time as a function of total\\\midrule
$2n$ &$4n$ &$\Theta(N^2)$\\
$n^2$ &$n^2+2n$ &$\Theta(N)$\\
$n^3$ &$n^3+2n$ &$\Theta(N^{2/3})$\\
$n^6$ &$n^6+2n$ &$\Theta(N^{1/3})$\\
\bottomrule\end{tabular}}{In every row the time as a function of $n$ is $\Theta(n^2)$.}

\section{The triangular fiber}
For margins $(n,2n)$ and $(n,n,n)$ the first row is a weak composition of $n$ into three parts. The second row is then determined. Each move transfers a unit between two parts. In ordinary coordinates $(x,y)$ for the first two parts, the directions are
\[
 (1,0),\quad(0,1),\quad(1,-1).
\]
The embedding below uses axes at sixty degrees to show the symmetry of the three transfers.

\fig{\begin{tikzpicture}[scale=.74]
\foreach \i in {0,...,8}\foreach \j in {0,...,8}{
\ifnum\numexpr\i+\j<9
\coordinate (u) at ({\i+.5*\j},{.866*\j});
\ifnum\numexpr\i+\j<8
\draw[sea!40] (u)--++(1,0)--++(-.5,.866)--cycle;
\fi
\fill[navy] (u) circle(1.7pt);
\fi}
\draw[rust,very thick,<->] (0,-.32)--(8,-.32) node[midway,below] {$n$};
\node[above] at (4,6.98) {$(0,8,0)$};
\end{tikzpicture}}{The graph for $n=8$. Each point has six signed proposals before the feasibility check. The boundary creates holding probabilities.}

There are $(n+1)(n+2)/2$ states. The time is of order the number of states. The theorem does not identify the worst vertex or a leading constant.

\section{The hexagonal fiber}
With margins $(3n,3n)$ and $(2n,2n,2n)$ the first row is a composition of $3n$ with each entry at most $2n$. Subtracting $n$ in each coordinate places the center at zero. The graph is the triangular lattice clipped at the six inequalities
\[
 |x|\le n,\qquad |y|\le n,\qquad |x+y|\le n.
\]

\fig{\begin{tikzpicture}[scale=.72]
\foreach \i in {-4,...,4}\foreach \j in {-4,...,4}{
\pgfmathtruncatemacro{\ok}{abs(\i+\j)}
\ifnum\ok<5
\fill[sea] ({\i+.5*\j},{.866*\j}) circle(2pt);
\fi}
\draw[navy,thick] (4,0)--(2,3.464)--(-2,3.464)--(-4,0)--(-2,-3.464)--(2,-3.464)--cycle;
\draw[rust,very thick,<->] (-4,0)--(4,0);
\node[fill=white,inner sep=2pt] at (0,0) {$2n$};
\end{tikzpicture}}{A balanced two-row table with $n=4$. One coordinate changes by eight between the two marked extremes.}

There are $6j$ points on the shell of radius $j>0$ in these lattice coordinates. The state count is $1+3n(n+1)$. The maximum coordinate width is $2n$ and the total is $6n$. The same order theorem covers both the triangle and the hexagon without requiring their heat kernels.

\section{Forbidden cells}
In a table with structural zeros, let $E$ be the fixed set of allowed cells. View it as the edge set of a bipartite graph. A simple even cycle carries two alternating sign patterns. The list containing one orientation of every simple cycle suffices. For the complete graph, four-cycles already suffice.

Rapallo \cite{rapallo} used elimination to construct Markov bases in the presence of structural zeros. For a fixed support we take the full cycle list, which may contain redundant moves. The added conclusion from Theorem~\ref{th:main} is a time estimate for this list. The square of the largest feasible cell range gives the order of the mixing time, even as the margins vary. The support can reduce that range, so the unrestricted four-term formula need no longer apply. Chapter~21 gives a residual network calculation for the restricted ranges.

\fig{\begin{tikzpicture}[scale=1.05]
\foreach \i in {1,2,3}{
\node[circle,fill=navy,text=white] (a\i) at (0,-1.5*\i) {$r_\i$};
\node[circle,fill=sea,text=white] (b\i) at (5,-1.5*\i) {$c_\i$};}
\foreach \i in {1,2,3}\draw[navy,very thick] (a\i)--(b\i);
\draw[rust,dashed,very thick] (a1)--(b2) (a2)--(b3) (a3)--(b1);
\end{tikzpicture}}{No rectangle is available. The solid and dashed edges alternate around a six-cycle. A single move of degree three connects the fiber. Crossings in the drawing are not vertices.}

If all six margins here equal $n$, every solid edge has value $j$ and every dashed edge has value $n-j$. The allowed cycle gives a path of length $n$. Retaining only rectangles would leave every state isolated. The proof for general supports is given with integer flows.

\chapter{Higher-order tables}
\section{Three one-way margins}
An $I\times J\times K$ array has one-way margins
\[
 a_i=x_{i++},\quad b_j=x_{+j+},\quad c_k=x_{++k}.
\]
The plus symbol means summation. All three vectors have total $N$. A move can exchange one of the labels between two observations. Moves producing zero change are omitted and identical directions are counted once.

The endpoints in the next display are the classical multiway Fr\'echet bounds for one-dimensional margins \cite{fienberg}. In the language of graphical models, mutual independence has an edgeless, hence decomposable, graph. Dobra \cite{dobra} established the sufficiency of primitive swaps for decomposable graphical models. Here we specify a single-label exchange list and use the largest of the classical cell ranges to quantify the number of proposals needed for uniform sampling.

\begin{corollary}\label{co:three}
For fixed dimensions and all cells available define
\begin{align*}
 U_{ijk}&=\min(a_i,b_j,c_k),\\
 L_{ijk}&=(a_i+b_j+c_k-2N)_+,\\
 W&=\max_{ijk}(U_{ijk}-L_{ijk}).
\end{align*}
The exchange walk has mixing time $\Theta(W^2)$ at fixed precision on nontrivial fibers.
\end{corollary}

A fixed list of exchanges between types is important. If one instead samples a pair of labeled observations from the current table, the proposal probabilities depend on the counts. The uniform law on assignments of labels induces multinomial weights on tables. The same feasible set can thus define distinct sampling questions.

\section{One example with rare labels}
Let each axis have two categories with counts $(H,n)$, $H\ge2n$. Here $N=H+n$. The common cell with three large labels has range
\[
 [H-2n,H].
\]
The largest coordinate width in this example is $D=2n$.

\fig{\begin{tikzpicture}[x=.76cm,y=.74cm]
\foreach \j/\a in {0/A,1/B,2/C}{
\node[left] at (0,-\j) {$\a$};
\draw[sea,thick] (0,-\j-.23) rectangle (10,-\j+.23);
\fill[rust!65] (2*\j,-\j-.21) rectangle ++(2,.42);}
\draw[navy,thick] (6,-2.6)--(6,-3)--(10,-3)--(10,-2.6);
\node at (8,-3.45) {common};
\end{tikzpicture}}{Ten labeled positions with two rare labels on each axis. Placing their complements in disjoint blocks leaves four positions with three common labels. Aligning the blocks would leave eight.}

Every nonnegative integer array corresponds to some labeling of the positions. We use this representation to prove attainability and connectivity. No random labeling is used in the Markov kernel.

\section{Three two-way margins}
For the no-three-factor-interaction configuration the constraints are
\[
 x_{ij+}=a_{ij},\quad x_{i+k}=b_{ik},\quad
 x_{+jk}=c_{jk}.
\]
The elementary label swaps above can disturb these margins. One must use a connecting list for this new matrix. The Graver construction in Chapter~10 is one general choice. Computationally smaller bases can be substituted whenever their connectivity is known.

Aoki and Takemura \cite{at} studied minimal connecting moves for $3\times3\times K$ tables with fixed two-dimensional margins. Their work addresses the choice of moves for conditional testing. Our time estimate can be applied once the moves are chosen. For example, take a fixed connecting basis for $3\times3\times4$ tables and select its signed moves uniformly. With a uniform target, the walk takes order $D^2$ proposals across arbitrary feasible margins. The dilation in the table below specializes this estimate to order $N^2$. The distinction between the uniform and conditional laws is important here.

For a dilation with a strictly positive real solution, the dimension is $(I-1)(J-1)(K-1)$. In the table below $N$ is the dilation factor, so total count is a fixed multiple of $N$.

\tab{\begin{tabular}{lrrr}\toprule
Shape&dimension&states&steps\\\midrule
$2\times2\times2$&1&$\Theta(N)$&$\Theta(N^2)$\\
$2\times3\times3$&4&$\Theta(N^4)$&$\Theta(N^2)$\\
$3\times3\times3$&8&$\Theta(N^8)$&$\Theta(N^2)$\\
$3\times3\times4$&12&$\Theta(N^{12})$&$\Theta(N^2)$\\
$4\times4\times4$&27&$\Theta(N^{27})$&$\Theta(N^2)$\\
\bottomrule\end{tabular}}{The width grows linearly in each row. Constants in the last column can change with shape and move set.}

At arbitrary margins one can compute each coordinate range by a pair of integer programs. Feasibility of a real table alone is insufficient for this procedure.

\section{Hierarchical specifications}
Let $\mathcal I$ be a fixed Cartesian product of finite level sets. For a family $\mathcal H$ of subsets of factors, retain the marginal table on each $H\in\mathcal H$. Every retained cell is a sum of a fixed subset of the original cells. Stacking their indicators gives an integer matrix. Including one complete marginal fixes the total.

The algebraic criterion of Diaconis and Sturmfels \cite{ds}, Theorem 3.1, characterizes move lists that connect every fiber by generation of the associated toric ideal. In decomposable graphical models, the swap construction in \cite{dobra} makes this criterion concrete. The following consequence concerns a different choice faced by a sampler. If several fixed lists are available, how much can their mixing times differ as the same margins are scaled up?

\begin{corollary}
For a fixed hierarchical specification and fixed levels, every fixed Markov basis on a feasible dilation of a bounded positive-dimensional slice gives uniform mixing in $\Theta(N^2)$ proposals at threshold $1/4$.
\end{corollary}

The statement covers decomposable and nondecomposable specifications equally. Their difference matters in constructing or storing a move set. The proof allows constants depending on that choice.

For independent observations with Poisson cell counts, conditioning on sufficient statistics in the corresponding log-linear model typically yields
\[
 \pi_{\rm cond}(x)\propto\prod_{i\in\mathcal I}(x_i!)^{-1}.
\]
This measure can concentrate in a small fraction of the feasible set. The width of the full fiber need not be the scale of its fluctuations. A conditional test using these weights requires a different mixing analysis.

\chapter{Balanced binary designs}
\section{What is sampled}
A row is a vector $s\in\{-1,1\}^k$. A design with repetitions has a nonnegative integer count $x_s$ for each pattern. We distinguish the factors and the two labels, and ignore row ordering. The uniform distribution gives equal weight to feasible count vectors.

Strength two means that each pair of columns exhibits all four sign pairs equally often. With $N=4\lambda$ rows, the constraints in contrast coding are
\[
 \sum_s x_s=N,\qquad \sum_s s_i x_s=0,
 \qquad \sum_s s_i s_j x_s=0\quad(i<j).
\]
They are equivalent to the usual count formulation by expanding $(1+a s_i)(1+b s_j)/4$.

The rows of this constraint matrix are orthogonal under ordinary summation over signs. Hence the free dimension is
\[
 q=2^k-1-k-\binom k2.
\]
For $k\ge3$ the uniform real design is positive and the three-factor contrast is a nonzero free direction. By dilation, the mixing time is of order $N^2$ along feasible sizes, for every fixed list connecting these fibers.

Fontana and Rapallo \cite{fr} study the construction of orthogonal arrays by taking unions of smaller arrays, using Hilbert bases for the count vectors. Unions add their run counts. In the walk considered here, each transition keeps the run count fixed. This requires moves between designs of equal size. The quadratic time estimate applies as soon as such a list connects the balanced fibers.

\section{Why the four-factor case is useful}
A universal basis for the binary complete graph on four factors is described by Develin and Sullivant \cite{dev}. Their list has twenty degree-four moves and forty degree-six moves. Our target margins are balanced at every size. The twenty quartic directions are already present in that basis. The assertion below concerns their sufficiency on this restricted family and the time needed when these directions alone are used. It leaves the all-margin basis unchanged.

\begin{theorem}[Balanced four-factor fibers]\label{th:oa}
For four factors the balanced fiber is nonempty for every integer $\lambda\ge2$ and is empty for $\lambda=1$. Twenty quartic directions suffice for all the nonempty balanced fibers. In the original count coordinates,
\[
 D=\left\lfloor\frac{2\lambda}{3}\right\rfloor.
\]
The half-lazy walk with these directions therefore mixes in $\Theta(\lambda^2)$ proposals at fixed precision.
\end{theorem}

The directions are described by five contrasts. Up to sign they are the images of $e_i+e_j$ and $e_i-e_j$ in five dimensions, $i<j$. A proof of connectivity must respect both parity and the nonnegative boundary. We give the reduction algorithm in Chapter~20.

\tab{\begin{tabular}{rrrr}\toprule
Factors&dimension&directions used&width\\\midrule
2&0&0&0\\
3&1&1&$\lambda$\\
4&5&20&$\lfloor 2\lambda/3\rfloor$\\
\bottomrule\end{tabular}}{The listed directions suffice for balanced fibers. The statement does not address minimality of the last list.}

\section{An eight-run check}
For $k=3$ partition the eight patterns according to the sign of $s_1s_2s_3$. All four cells in one group have value $j$, and all four in the other have value $\lambda-j$. At $N=8$ the complete fiber can be displayed in three rows.

\tab{\begin{tabular}{cccc}\toprule
$j$&positive group&negative group&support\\\midrule
0&0,0,0,0&2,2,2,2&4\\
1&1,1,1,1&1,1,1,1&8\\
2&2,2,2,2&0,0,0,0&4\\
\bottomrule\end{tabular}}{All three count vectors receive probability $1/3$. A uniform ordering of labeled runs would weight the middle vector more heavily.}

At four factors there are five missing characters. Their columns take sixteen sign patterns of length five. This explains why the free coordinates in Theorem~\ref{th:oa} have a parity constraint and why moves changing two coordinates at once are convenient.

\chapter{Flows and integer programs}
\section{A capacitated network}
Let $G$ be a fixed finite loopless directed graph with labeled arcs. Permit parallel arcs. Given integer supplies $b_v$ and bounds $l_e\le u_e$, a feasible flow satisfies
\[
 \sum_{e\text{ out of }v}x_e-\sum_{e\text{ into }v}x_e=b_v,
 \qquad l_e\le x_e\le u_e.
\]
We assume integer feasibility. Set $w_e$ equal to the range of the flow on arc $e$ over the feasible integer solutions.

The max-flow min-cut theorem of Ford and Fulkerson \cite{ff} supplies the optimization tool for finding these extrema. Differences of feasible flows are circulations, and cycle decomposition supplies the connecting moves. Here the two classical constructions have complementary roles. The cuts determine the width, while the cycles specify the walk whose uniform mixing time is controlled by that width.

\begin{corollary}\label{co:flow}
Use every simple cycle of the underlying multigraph, assigning signs by traversal relative to the chosen orientations. Include cycles of two parallel arcs. For the fixed uniform signed proposal list on a nontrivial fiber,
\[
 \mix(1/4)\asymp_G (\max_e w_e)^2.
\]
The constants are independent of all capacities, lower bounds and supplies.
\end{corollary}

Only the ranges on the feasible set matter. An edge can have enormous capacity and zero width. The optimization needed to determine the widths reduces to ordinary residual network flow. Chapter~21 gives a formula with a cut certificate.

\section{A bridge and two routes}
Consider arcs from $s$ to $a,b$, from $a,b$ to $t$, and a final bridge from $t$ to $z$. Send $H$ units from $s$ to $z$. All lower bounds vanish. Let the capacities of the upper route be $p$ and those of the lower route $q$. Give the bridge capacity $U\ge H$.

\fig{\begin{tikzpicture}[scale=1.1]
\foreach \i/\x/\y in {s/0/0,a/2/1.3,b/2/-1.3,t/4/0,z/6/0}
\node[circle,draw=navy,minimum size=7mm] (\i) at (\x,\y) {$\i$};
\draw[->,thick,sea] (s)--node[above]{$p$}(a);
\draw[->,thick,sea] (a)--node[above]{$p$}(t);
\draw[->,thick,sea] (s)--node[below]{$q$}(b);
\draw[->,thick,sea] (b)--node[below]{$q$}(t);
\draw[->,very thick,rust] (t)--node[above]{$U$}(z);
\end{tikzpicture}}{The bridge always carries $H$. Its unused capacity has no effect on convergence.}

The upper route carries an integer $j$ in
\[
 \max(0,H-q)\le j\le \min(p,H).
\]
The lower route carries $H-j$. A unit cycle update changes $j$ by one. With $p=q=H$ the width is $H$. With $p=q=H/2+1$ and even $H$ it is two. These examples have the same supply, graph and bridge capacity.

\section{Inequality descriptions}
For fixed $C\in\Z^{p\times m}$ let
\[
 S_h=\{x\in\N^m:Cx\le h\}
\]
be finite and nonempty. Introduce one nonnegative slack per inequality. The augmented matrix and fiber are
\[
 A=[C\ I_p],\qquad (x,s)=(x,h-Cx).
\]
Each original state has precisely one lift. Counting measure pushes forward to counting measure. If $W$ is the maximum original coordinate width, then
\[
 W\le D\le\max(1,\|C\|_{\infty\to\infty})W.
\]
Thus the general estimate holds in the original width for a fixed connecting list on the lifted space.

This includes fixed item weights and a varying capacity, or fixed production constraints with changing resources. For a fixed matrix one may precompute a finite universal move list. The theorem gives no small upper bound on the size of that list. It also gives no bound polynomial in the binary length of a capacity. For $0\le x\le 2^j$, the unit walk takes order $4^j$ attempts even though the bound has only $j+1$ binary digits.

Vir\'ag \cite{virag} obtained a quadratic upper bound for nearest-neighbor walks under a lattice convexity condition. The connection with inequality descriptions depends on the move graph. Coordinate steps need not connect the feasible integer points, even in a basis of the integer kernel, as the example in Chapter~11 illustrates. For the slack formulation the hypothesis to verify is connectivity under the chosen fixed moves. The theorem then supplies both bounds in terms of the original coordinate widths.

\section{What a width computation buys}
For a new right hand side, solve the two integer optimization problems
\[
 l_i=\min_{x\in S_h}x_i,\qquad u_i=\max_{x\in S_h}x_i
\]
for each $i$. The maximum difference is a scale parameter for the walk. The computation does not produce an explicit tolerance certificate unless the constants are also controlled. For example, doubling all the widths need not multiply a particular mixing time by exactly four.

\tab{\begin{tabular}{>{\raggedright\arraybackslash}p{.36\linewidth}>{\raggedright\arraybackslash}p{.48\linewidth}}\toprule
Data available&Consequence\\\midrule
A connecting move list&Every state can be reached.\\
Coordinate ranges&Time scale up to fixed constants.\\
A positive feasible dilation&Polynomial order in the dilation factor.\\
A closed list of cycles&Residual flow computations suffice for network widths.\\
An explicit smoothing bound&An upper bound with a numerical tolerance can be computed.\\
\bottomrule\end{tabular}}{Several different levels of information about a sampler.}

In particular, solving a counting problem is not a prerequisite for evaluating the order of the mixing time. The sequence of linear objectives is especially convenient for network models, where integer endpoints follow from augmentation.

\chapter{Questions left open}
\section{Dependence on the matrix}
The paths in the tube proof are selected by a finiteness principle. Even a coarse prediction for the dependence on matrix size would be useful. One target is an explicit upper bound on the length of the minimal-start witnesses in terms of the maximum entry, the dimensions and the largest move. A useful comparison should distinguish a universal basis from a list that connects only a prescribed region of right hand sides.

For fixed-size tables a separate question is how the best constants scale as the number of rows and columns grows. The proof of the main theorem first fixes the matrix. It does not justify exchanging a limit in the margins with a limit in the dimensions. A comparison across dimensions needs bounds tracking the geometric and analytic constants simultaneously.

\section{Choosing proposal weights}
Uniform weights maximize the gap when a symmetry group of the fiber acts transitively on the move directions. We include the short variational argument in Part II.

The corresponding optimization at a fixed total variation threshold is less direct. A power of a matrix depends nonlinearly on the proposal probabilities. Even when the slowest exponential rate is optimal, the finite-time distance can depend on several spectral projections. Determining when symmetry gives an optimizer of the whole distance curve is a separate question.

\section{A limit shape and its boundary}
On a fixed dilation the scaled difference operator applied to a smooth function at an interior point suggests a diffusion matrix
\[
 C_B=\frac1{4s}\sum_{g\in B_*}gg^\top,
\]
where $B_*$ consists of directions in the affine direction space of the slice. Directions outside that space are always rejected. An interior calculation does not by itself specify the boundary condition or convergence from corner initial states.

The interval calculation shows what is needed to go beyond an order estimate. One must control the transition densities at positive times with enough uniformity to pass a supremum through a limit. If some widths remain bounded, a single scaled spatial position may represent several microscopic layers. Transitions between those layers may alter the limiting coefficient.

\section{What the width determines}
For a fixed family the largest coordinate range sets the relaxation and mixing scales, even when the state count changes by a large power. The proof separates two mechanisms. Conformal decompositions approximate segments by feasible integer points, and minimal attainable starts supply bounded paths between consecutive points. Their combination controls volume growth and energy dissipation at every radius.

This leaves a precise distinction between a connectivity problem and a quantitative one. On a selected family, one may search for a smaller list that retains connectivity. The theorem then gives the growth order. To decide whether that list improves an actual sampler requires information about constants, cost per proposal and the target measure. These questions persist even on fibers with only a few free coordinates.

\division{II}{Proofs}
\chapter{Finite displacement data}
\section{The order on the orthant}
The discrete part of the argument uses two kinds of minimality. A displacement is minimal if no smaller displacement points in the same orthant. A starting state for a prescribed displacement is minimal if a path realizing that displacement cannot be translated down to any smaller starting state, even after replacing the path. The two finite lists answer different questions.

On $\N^m$ write $a\preceq b$ for componentwise inequality.

\begin{lemma}[Dickson]
Every subset of $\N^m$ has finitely many minimal elements. Every point in the subset dominates one of them.
\end{lemma}
\begin{proof}
An infinite sequence of nonnegative integers has an infinite nondecreasing subsequence. If some value repeats infinitely often, take that value. Otherwise each bounded set of values occurs finitely often and we can select a strictly increasing subsequence. Apply this observation successively to each coordinate, retaining the earlier monotonicity. An infinite sequence of distinct minimal elements would contain a comparable pair. Finally the lower box of any given point is finite and a nonempty intersection with the subset has a minimal element.
\end{proof}

\section{A finite conformal list}
For $v,w\in\Z^m$ call $v$ conformal to $w$ if
\[
 v_iw_i\ge0,\qquad |v_i|\le |w_i|\quad(1\le i\le m).
\]
A zero coordinate of $w$ then forces the same zero in $v$. In each of the $2^m$ closed orthants take the nonzero integer kernel elements minimal under this partial order. Let $\mathcal G$ be the union with duplicates removed. These are the Graver moves, including both signs.

\begin{lemma}\label{le:conf}
The set $\mathcal G$ is finite. Every $w\in\ker_{\Z}A$ has a representation
\[
 w=\sum_{g\in\mathcal G} n_g g,\qquad n_g\in\N,
\]
with every summand conformal to $w$.
\end{lemma}
\begin{proof}
Absolute values identify each closed orthant with $\N^m$ on integer points. Apply Dickson's lemma. For $w\ne0$, choose a minimal nonzero kernel element below it in that orthant. Subtract it. The residual is still in the same orthant and has strictly smaller integer one-norm. Induction terminates. Group repeated terms. For zero take all coefficients zero.
\end{proof}

Every partial sum in any order has each coordinate between zero and the corresponding coordinate of $w$. This fact will protect nonnegativity even when both endpoints lie on the boundary.

\section{A universal connecting list}
Write $g=g^+-g^-$ with $g^+_i=\max(g_i,0)$ and $g^-_i=\max(-g_i,0)$. The equality
\[
 Ag^+=Ag^-
\]
gives the smallest nonnegative pair with displacement $g$ in the sense of coordinatewise translation. If $x+g\ge0$ then $x\ge g^-$.

Taking $w=y-x$ in Lemma~\ref{le:conf}, each partial sum added to $x$ stays nonnegative. This proves that $\mathcal G$, with signs identified, is a Markov basis. In particular every fixed matrix has some finite universal connecting list. The walk considered here may use a much smaller list $B$.

A common way to compare the two lists is to pick a path from $g^-$ to $g^+$ in the fiber of $Ag^-$ and then translate it. For a Markov basis $B$ the path is available. Without this universal property it may fail to exist. A state with extra resources can still realize the displacement. The next argument records exactly how much extra slack can be necessary without tying it to a particular right hand side.

\section{The set of legal starts}
For $h\in\Z^m$ put
\[
 S_h=\{u\in\N^m:u\leadsto u+h\text{ by signed }B\text{ steps in }\N^m\}.
\]
Feasibility of the endpoint is part of the definition. A path automatically stays in the fiber of $Au$. If $S_h$ is empty we have no requirement for this displacement.

\begin{lemma}[Local replacement]\label{le:replace}
For each finite $J$ there is $T_J<\infty$ such that whenever $\norm h\le J$ and $u\in S_h$, one can reach $u+h$ from $u$ in at most $T_J$ steps. All states on this route lie within maximum-norm distance $LT_J$ of $u$.
\end{lemma}
\begin{proof}
Translating an entire legal path by any $v\in\N^m$ gives another legal path. Hence $S_h$ is upward closed. Choose one witnessing path at each of its finitely many minimal elements. There are only finitely many $h$ to consider. Take $T_J$ to be the largest length chosen, or one if larger. For $u\in S_h$, select a minimal $a\preceq u$ and translate its path by $u-a$. Each step changes each coordinate by at most $L$, proving the last assertion.
\end{proof}

The witnessing paths are chosen across all right hand sides simultaneously. No bound on their total number or their length is assumed in advance.

\section{When a move needs slack}
Take $A=(1,1)$ and use the two moves
\[
 2(1,-1),\qquad 3(1,-1).
\]
At total one the two states cannot communicate. At total three the first coordinate follows the graph below.

\fig{\begin{tikzpicture}[scale=1.14]
\foreach \i in {0,1,2,3}{
\fill[navy] (2*\i,0) circle(2.5pt);
\node[below] at (2*\i,0) {$\i$};}
\draw[sea,thick] (0,0) .. controls (1,1.6) and (3,1.6) .. (4,0);
\draw[sea,thick] (2,0) .. controls (3,-2) and (5,-2) .. (6,0);
\draw[rust,thick] (0,0) .. controls (1,3) and (5,3) .. (6,0);
\end{tikzpicture}}{The path from 0 to 1 can use the intermediate state 3. At total one this state is absent.}

The interval remains connected at every larger total because the new right endpoint connects back by subtracting two. In particular, starting at $(0,3)$ one can gain one in the first coordinate via $(3,0)$. Subtracting the common part $(0,2)$ of the endpoints would force a path in the disconnected fiber of total one.

This demonstrates why taking minimal elements among all attainable starts is essential. Merely checking nonnegativity of the two proposed endpoints after a downward translation would lose information about the allowed paths.

\chapter{Following a real segment}
\section{Rounding without leaving a fiber}
Let $x,y\in F$ and fix a conformal decomposition of $y-x$. Use the same decomposition at every time parameter $u\in[0,1]$. Set
\[
 z(u)=x+\sum_g\lfloor u n_g\rfloor g,
 \qquad \ell(u)=(1-u)x+uy.
\]
Since the coefficients of $z(u)-x$ are bounded by the original counts, $z(u)$ lies in the coordinate box between the endpoints. The equality constraints hold exactly. Consequently
\[
 z(0)=x,\quad z(1)=y,\quad z(u)\in F.
\]
With $J_0=\sum_{g\in\mathcal G}\norm g$ we have
\[
 \norm{z(u)-\ell(u)}
 \le\sum_g\{un_g\}\norm g\le J_0,
\]
where braces denote fractional part. The error depends on the number of distinct primitive directions and their lengths. The multiplicities do not enter. Rounding each coordinate of $\ell(u)$ separately would generally violate $Az=b$.

The rounded point need not lie on the path ultimately used by a random walk. Its role is to specify checkpoints which are legal states. The actual path from one checkpoint to the next will use only moves from $B$.

\section{A common clock}
\begin{lemma}[Paths in a fixed tube]\label{le:tube}
Let $q_0$ be any positive integer at least $\norm{x-y}$. There is a path divided into $q_0$ successive blocks of length at most a fixed $T$. Every vertex of block $i$, $0\le i<q_0$, is within
\[
 W_0=J_0+LT
\]
in maximum norm of $\ell(i/q_0)$. Empty blocks are allowed.
\end{lemma}
\begin{proof}
At times $i/q_0$ the real segment advances by at most one in maximum norm. The rounded points thus differ by at most $1+2J_0$. They belong to the same connected fiber, so their displacement is attainable from the earlier point. Apply Lemma~\ref{le:replace} with $J=1+2J_0$ and set $T=T_J$. The distance bound follows by adding the rounding error and the possible excursion within the block.
\end{proof}

\fig{\begin{tikzpicture}[scale=.82]
\fill[sea!10] (0,-.75)--(8,2.25)--(8,3.75)--(0,.75)--cycle;
\draw[sea,dashed,thick] (0,0)--(8,3);
\draw[navy,thick] (0,0)--(1,0)--(1,.6)--(3,.6)--(3,1.4)--(5,1.4)--(5,2)--(6,2)--(6,2.8)--(8,2.8)--(8,3);
\foreach \x/\y in {0/0,1/.6,3/1.4,5/2,6/2.8,8/3}\fill[rust] (\x,\y) circle(2.8pt);
\end{tikzpicture}}{Schematic path with checkpoints. The width of the shaded tube is independent of the length of the segment.}

\section{Metric consequences}
Every step travels at most $L$ in maximum norm. Conversely take $q_0=\norm{x-y}$ for distinct integer states. The tube lemma gives
\[
 \norm{x-y}/L\le d_b(x,y)\le T\norm{x-y}.
\]
In particular $R\asymp D$. We use $H=T$ henceforth.

The assertion also has a local version. If $x,y$ lie in $Q(o,r)$, both are within maximum-norm distance $Lr$ of $o$. Convexity of the real norm ball places the segment there too. The block construction stays within $Lr+W_0$ in that norm. Applying the metric estimate between $o$ and each visited vertex places the path in
\[
 Q(o,A_0r),\quad A_0=\max(1,H(L+W_0)),
 \qquad r\ge1.
\]
This conversion uses the global distance on the whole graph. It makes no claim about a shortest path in the smaller induced subgraph.

The ability to choose the same $q_0$ for all pairs in a ball will be used in the variance estimate. If paths were parametrized only by their individual lengths, counting incidences at a prescribed time could incur an extra summation over those lengths.

\section{A coordinate obstruction}
We record a limitation on changes of lattice basis. For an integer $a\ge2$ take the simplex with vertices
\[
 0,\quad e_1,\quad e_2,\quad(1,1,a)
\]
in three dimensions. In coordinates $(u,v,w)$ it is cut out by
\[
 w\ge0,\quad au-w\ge0,\quad av-w\ge0,\quad
 a-au-av+w\ge0.
\]
Indeed $w/a$, $u-w/a$, $v-w/a$ and $1-u-v+w/a$ are its barycentric weights. If $0<w<a$ is integral then $u,v\ge1$ while $u+v<2$. At $w=0$ the first three vertices remain, and at $w=a$ only the last one. Thus the four vertices exhaust the lattice points.

The three differences from zero form a matrix of determinant $a$. The subgroup of all differences has index $a$ in $\Z^3$. An integral change of basis preserves this index. If the coordinate-neighbor graph were connected, its paths would express all differences using the coordinate axes that occur as edges. Full real affine dimension requires that all three axes occur. The difference subgroup would then contain all unit vectors, contradicting the index.

\section{An obstruction at unbounded width}
Introduce a vector $s$ of four nonnegative slacks equal to the four left sides of the preceding inequalities. With $v_0=(u,v,w)$ this gives
\[
 s-Hv_0=(0,0,0,a)^\top,
 \quad H=\begin{pmatrix}
 0&0&1\\ a&0&-1\\ 0&a&-1\\ -a&-a&1
 \end{pmatrix}.
\]
The integer kernel of this matrix presentation is exactly $\{(z,Hz):z\in\Z^3\}$. Projection onto the original coordinates is a lattice isomorphism. The index obstruction therefore survives in the slack presentation.

Adjoin a pair $j+j'=N$. The resulting product has integer kernel rank four and integer states of full affine dimension for $N\ge1$. Their difference subgroup still has index $a$. The width diverges with $N$ for the same fixed matrix. Use a Graver list to obtain connectivity for every right hand side.

This example distinguishes the intrinsic move graph from nearest-neighbor graphs after changes of coordinates. It does not exclude proving estimates by comparison to a different lattice domain with additional points. The distinction matters in reading the lattice convexity discussion of \cite{dhs}. The proof of the fiber estimates uses only the two finiteness lemmas and the path construction given here.

\chapter{Volumes at all scales}
\section{The contraction argument}
Let
\[
 U(x,r)=\{y\in F:\norm{x-y}\le r\}.
\]
To compare radii $r$ and $2r$, contract each point toward $x$ by the same factor. The rounded segment construction makes the image integral.

\begin{lemma}
For a constant $C_U$ depending only on $A$,
\[
 |U(x,2r)|\le C_U|U(x,r)|,\qquad r>0.
\]
\end{lemma}
\begin{proof}
If $r\ge2J_0$, choose for each $y\in U(x,2r)$ its rounded point at time $1/4$. It lies within $r/2+J_0\le r$ of $x$. Two points with the same image have one-quarter of their difference bounded by $2J_0$ in maximum norm. Their distance is at most $8J_0$. A set of integer points of that diameter contains at most $(8J_0+1)^m$ points. Counting preimages proves the inequality. When $r<2J_0$, count all points of the enclosing box of radius $2r$ and use $|U(x,r)|\ge1$.
\end{proof}

This argument needs no lower bound on the volume of a real slice. A slice may lie in a face of the orthant, or its integer points may occupy only a few layers.

\section{Changing the metric}
The two inclusions
\[
 U(x,r/H)\subseteq Q(x,r)\subseteq U(x,Lr)
\]
give the desired doubling in graph distance. Indeed, with $j=\lceil\log_2(2LH)\rceil$,
\begin{align*}
 V(x,2r)&\le |U(x,2Lr)|\\
 &\le C_U^j |U(x,r/H)|\le C_U^j V(x,r).
\end{align*}
Enlarge $C_V$ if necessary so $C_V\ge2$, and set $p=\log_2 C_V$. Iterating with the least integer number of doublings gives
\[
 V(x,a r)\le C_V a^p V(x,r),\qquad a\ge1.
\]
This exponent need not be an actual dimension. It only records an upper rate of volume growth. We obtain
\[
 V(x,r)\ge C_V^{-1} M (r/R)^p,\quad 0<r\le R.
\]
At radius one a vertex has at most $2s$ neighbors, so
\[
 M\le C_V(1+2s)R^p.
\]
This last inequality will ensure that a radius selected by a smoothing argument never has to be smaller than one.

\section{Packing and overlap}
Fix $r\ge1$. Choose a maximal family $x_i$ with pairwise distances greater than $r$. Since the graph is finite this can be done greedily. The balls $Q_i=Q(x_i,r)$ cover the graph. The balls of radius $r/2$ about the same centers are disjoint.

\begin{lemma}\label{le:pack}
Every point belongs to at most $C_V^4$ of the balls $Q(x_i,2r)$.
\end{lemma}
\begin{proof}
If $z\in Q(x_i,2r)$, the ball of radius $r/2$ about $x_i$ lies in $Q(z,3r)$. Conversely $Q(z,3r)\subseteq Q(x_i,5r)$. Four doublings from $r/2$ suffice to reach $5r$. Thus each disjoint small ball has at least $C_V^{-4}V(z,3r)$ points. Summing proves the claim.
\end{proof}

The same overlap bound works for edges counted in the induced subgraphs. Any ball containing the two ends contains the first end. For nonnegative numbers $a_x$ we will also use
\[
 \sum_i\Big(\sum_{x\in Q_i}a_x\Big)^2
 \le C_V^8\Big(\sum_x a_x\Big)^2.
\]
Here the overlap constant can enter twice, once for each copy of the sum.

\section{A thin rectangular example}
Consider the counting measure on a rectangle with side lengths $h$ and $n$, $1\ll h\ll n$. At a corner the maximum-norm ball has exact volume
\[
 (1+\min(h,\lfloor r\rfloor))(1+\min(n,\lfloor r\rfloor)).
\]
Each factor doubles at most twice in size when the radius doubles. The growth exponent changes across the two side scales.

\fig{\begin{tikzpicture}[scale=.92]
\draw[->] (0,0)--(8,0) node[below] {$\log r$};
\draw[->] (0,0)--(0,5.5);
\node[anchor=west] at (.1,5.35) {$\log |U|$};
\draw[sea,very thick] (0,0)--(2,2.4)--(6,4.8)--(7.8,4.8);
\draw[navy,dashed] (2,0) node[below]{$\log h$}--(2,2.4);
\draw[navy,dashed] (6,0) node[below]{$\log n$}--(6,4.8);
\node[rust] at (1.9,1) [right] {two free axes};
\node[rust] at (4,4.45) {one free axis};
\end{tikzpicture}}{Schematic log-volume plot. The two slopes have ratio two. The final plateau is the whole state space.}

A lower estimate based on a uniform full-dimensional inscribed ball would deteriorate with $h/n$. The bounded multiplicity proof retains a fixed constant throughout.

\chapter{A local variance bound}
\section{An identity for ordered pairs}
Fix $Q=Q(o,r)$, $r\ge1$, and write $v=|Q|$. Expanding both sides gives
\[
 \sum_{x\in Q}(f(x)-f_Q)^2
 =\frac1{2v}\sum_{x,y\in Q}(f(x)-f(y))^2.
\]
The sum on the right is over ordered pairs. Set $q_0=\lceil 2Lr\rceil$ and invoke the tube lemma for each such pair. The resulting paths lie in $S=Q(o,A_0r)$ and have length at most $Tq_0$.

For an unoriented edge $e$ let $N_i(e)$ count traversals, including repetitions, in block $i$ over all ordered pairs. We claim
\[
 N_i(e)\le C v.
\]
This estimate controls a path family rather than a single path. The key is that fixing just one endpoint of a path restricts the choice of the other endpoint to a bounded set. Which endpoint to fix changes at the halfway time.

\section{Counting traversals}
Let $z$ be one endpoint of $e$ and write $u=i/q_0$. If block $i$ uses $e$ then
\[
 \norm{(1-u)x+uy-z}\le W_0.
\]
For $u\le1/2$, fix $y$. The possible first endpoints satisfy
\[
 \left\|x-\frac{z-uy}{1-u}\right\|_\infty
 \le 2W_0.
\]
There are at most $(4W_0+2)^m$ such integer vectors. There are $v$ choices for $y$. Each block can traverse the edge at most $T$ times. For $u>1/2$ fix $x$ instead and solve for $y$. It follows that
\[
 \sum_{i=0}^{q_0-1}N_i(e)\le q_0 T (4W_0+2)^m v.
\]

\fig{\begin{tikzpicture}[scale=.9]
\fill[sea!15] (1,1) rectangle (2,2);
\foreach \a in {1,1.25,1.5,1.75,2}
\draw[sea] (1.5,\a)--(8,1.5);
\fill[rust] (8,1.5) circle(3pt) node[right]{$y$};
\draw[navy,dashed] (3.5,.5)--(3.5,2.5);
\node at (1.5,.6) {$x$};
\node at (3.5,2.9) {fixed block};
\end{tikzpicture}}{At an early block the segment still retains at least half of a change in the first endpoint. A bounded target window permits a bounded set of starting points.}

\section{Summing along paths}
Let $\nabla_e f=f(u)-f(v)$ after giving each edge an arbitrary orientation. For the path $\eta_{xy}$, telescoping and Cauchy--Schwarz yield
\[
 (f(x)-f(y))^2\le Tq_0\sum_{e\in\eta_{xy}}|\nabla_e f|^2.
\]
An empty path contributes zero. Insert the traversal count in the pair identity to get
\begin{align*}
 \sum_Q|f-f_Q|^2
 &\le \tfrac12 T^2 q_0^2 (4W_0+2)^m
 \sum_{e\subset S}|\nabla_e f|^2\\
 &\le C r^2\E_S(f).
\end{align*}
The second step uses $q_0\le(2L+1)r$ and the edge weight $1/(4s)$. Each of the two powers of $r$ has a different origin. One comes from the length of a path and one from the number of possible blocks at which an edge is used.

The estimate already suffices on the entire graph. When $r=R$ the energy on the right is global and no enlargement needs to be tracked. To obtain the stated local theorem we next reduce the enlargement from $A_0$ to two.

\section{Joining neighboring averages}
Put $a=r/(4A_0)$. Suppose first $a\ge2$. Take a maximal subset of centers in $Q$ at pairwise distance greater than $a$. Balls $S_i$ of radius $a$ cover $Q$. Disjoint balls of radius $a/2$ lie in $2Q=Q(o,2r)$. Each has volume at least a fixed multiple of $v$, by doubling from $a/2$ to $2r$ at its center. Thus there are boundedly many centers.

Link centers at distance at most $3a$. To see connectivity, take any shortest path from a center to $o$. It remains in $Q$. Map each of its vertices to a nearest center using a fixed tie rule. Consecutive images have distance at most $2a+1\le3a$. All paths terminate at the same image of $o$.

For a link $i,j$, both $S_i,S_j$ lie in $U_i=Q(x_i,4a)$. The previous inequality at radius $4a$ uses edges within $Q(x_i,r)\subseteq2Q$. Jensen's inequality gives
\begin{align*}
 |f_{S_i}-f_{S_j}|^2
 &\le \frac C v\sum_{U_i}|f-f_{U_i}|^2\\
 &\le \frac{Cr^2}{v}\E_{2Q}(f).
\end{align*}
The constants depend on $A_0$ through a fixed number of doublings.

\section{Completing the local estimate}
Choose a reference center $x_1$. Chaining the last bound along a shortest path of links and using the bounded number of centers gives
\[
 |f_{S_i}-f_{S_1}|^2\le Cr^2\E_{2Q}(f)/v.
\]
Also $\sum_{S_i}|f-f_{S_i}|^2$ is no larger than the error around $f_{U_i}$, hence at most $Cr^2\E_{2Q}(f)$. Since $S_i\subseteq 2Q$, its size is at most $C_Vv$. Therefore
\begin{align*}
 \sum_Q |f-f_Q|^2
 &\le \sum_i\sum_{S_i}|f-f_{S_1}|^2\\
 &\le Cr^2\E_{2Q}(f).
\end{align*}
In the first line we used that the mean minimizes squared error.

When $1\le r<8A_0$, the number of states in the ball is bounded by the number of integer points in a box of radius $8LA_0$. Join each state to $o$ by a shortest path inside $Q$. Cauchy--Schwarz and bounded edge multiplicity give the same bound around $f(o)$, hence around the mean. When $r<1$ the variance is zero.

This proves Theorem~\ref{th:geo}. All preceding bounds hold without any global Markov basis condition beyond connectivity for the fiber being estimated.

\chapter{Relaxation and slow coordinates}
\section{Energy conventions}
Let $\langle f,g\rangle=\sum_{x\in F}f(x)g(x)$ and $\|f\|_p$ denote the counting-measure norms in Chapters~14--17. We use a subscript $\pi$ when averaging against $1/M$. For any real function $f$,
\begin{align*}
 \langle f,(I-P)f\rangle
 &=\tfrac12\sum_{x,y}P(x,y)(f(x)-f(y))^2\\
 &=\E_F(f).
\end{align*}
Symmetry permits exchange of the two endpoints in the squared terms. The diagonal cancels. The normalized form is $\E_F(f)/M$. Writing $\bar f=M^{-1}\sum_x f(x)$, diagonalization yields
\[
 \gamma=\inf_{f\ \mathrm{nonconstant}}
 \frac{\E_F(f)}{\sum_x(f(x)-\bar f)^2}.
\]
To see this explicitly, expand $f-\bar f$ in an orthonormal eigenbasis on the perpendicular complement of the constants. The quotient is a weighted mean of $1-\lambda_j$, $j\ge2$. The smallest value occurs for a second eigenfunction.

Taking radius $R$ in the local inequality makes both balls the full graph. Hence $\gamma\ge1/(C_PR^2)$. The metric comparison turns this into $\gamma\gtrsim D^{-2}$.

\section{A matching test function}
Choose a coordinate $i$ and states $x_-,x_+$ with
\[
 (x_+)_i-(x_-)_i=D.
\]
Set $U_-=U(x_-,D/4)$ and $U_+=U(x_+,D/4)$. Doubling twice at each center gives
\[
 |U_-|,\ |U_+|\ge M/C_U^2.
\]
For $f(x)=x_i$ we have $f(v)-f(u)\ge D/2$ whenever $u\in U_-$ and $v\in U_+$. Taking independent uniform states and retaining both orders of these two events gives
\[
 \V_\pi f=\frac1{2M^2}\sum_{u,v}(f(v)-f(u))^2
 \ge \frac{D^2}{4C_U^4}.
\]
An accepted proposal changes $f$ by at most $L$, and a rejection leaves it unchanged. Thus $\E_F(f)/M\le L^2/2$. Inserting this function in the quotient gives
\[
 \gamma\le 2L^2 C_U^4 / D^2.
\]

An exceptional outlier could in principle carry the entire diameter of a general graph. The doubling inequality at the two extrema rules out such an outlier for these fibers. The argument uses the distribution of the coordinate, with no assumption about where its mean lies.

\section{From a slow mode to a time lower bound}
Choose a real eigenfunction $\phi$ at $\lambda_2$, normalized by $\max|\phi|=1$, and a state $x_*$ where $\phi(x_*)=1$, changing its sign if needed. Its mean vanishes, so
\[
 \lambda_2^t=\sum_y\phi(y)(P^t(x_*,y)-\pi(y))
 \le2d_P(t).
\]
When $D$ is large, $0<\gamma\le1/2$ and
\[
 -\log(1-\gamma)=\int_0^\gamma\frac{du}{1-u}\le2\gamma.
\]
At a mixing time for $\eps$ it follows that
\[
 \mix(\eps)\ge \frac{\log(1/(2\eps))}{2\gamma}
 \ge \frac{\log(1/\eps)}{4\gamma}.
\]
The last step is exactly where the choice $\eps\le1/4$ is convenient.

This proof does not identify the worst state. In particular, an extremum of the slowest eigenfunction is only a witness for the lower bound. A mixture of faster modes may make another point worse at a particular finite time. The distinction matters when attempting a leading constant calculation.

\chapter{Smoothing a point mass}
\section{The logarithm to remove}
At a fixed starting state $x$, set $f_t(y)=P^t(x,y)$ and
\[
 u_t=M\|f_t\|_2^2.
\]
We have $u_0=M$, $u_t\ge1$ and
\[
 u_t-1=M\sum_y(f_t(y)-1/M)^2.
\]
Contraction on mean-zero functions gives
\[
 d_P(t)\le\tfrac12\sqrt{M-1}(1-\gamma)^t.
\]
This is useful after the initial concentration has dissipated. Used at time zero it gives an unnecessary factor of order $\log M$ in the upper bound for fixed precision.

The plan is to control $u_t$ while it is large by estimating $f_t$ on many small balls. At a given radius the local inequality controls the fluctuation about a local mean. The total mass controls those means. Small balls give a favorable coefficient of the energy. Large balls give a favorable coefficient of the total mass. Choosing the radius at each time trades these two errors against each other.

\section{A family of interpolation inequalities}
\begin{lemma}\label{le:nash}
There are constants $C,p$ such that, simultaneously for $1\le r\le R$ and all real $f$,
\[
 \|f\|_2^2\le C\left(r^2\E_F(f)
 +\frac1M(R/r)^p\|f\|_1^2\right).
\]
\end{lemma}
\begin{proof}
Cover $F$ by the balls of Lemma~\ref{le:pack}. On each ball use the exact decomposition
\[
 \sum_{Q_i}f^2=\sum_{Q_i}(f-f_{Q_i})^2+
 \frac1{|Q_i|}\Big(\sum_{Q_i}f\Big)^2.
\]
Summing the first terms costs at most $C_PC_V^4r^2\E_F(f)$ by edge overlap. In the second terms replace $f$ by $|f|$ before squaring. The inverse ball volume is bounded by $C_V(R/r)^p/M$ from uniform growth. The sum of squared masses is at most $C_V^8\|f\|_1^2$. Combining gives the claim.
\end{proof}

This family is a finite-volume version of a Nash inequality. At scales close to the diameter the mass term cannot be discarded, as is seen by substituting a constant function.

\section{Dissipation in one step}
For a probability vector $f_t$, symmetry gives $f_{t+1}=Pf_t$ when written as a column. Thus
\begin{align*}
 u_t-u_{t+1}
 &=M\langle f_t,(I-P^2)f_t\rangle\\
 &\ge M\langle f_t,(I-P)f_t\rangle
 =M\E_F(f_t).
\end{align*}
The scalar inequality is $1-z^2\ge1-z$ for $z\in[0,1]$. This is why additional holding is convenient for the first proof.

Increase the constant $C$ in Lemma~\ref{le:nash} so that $M\le 2CR^p$ and $C\ge1$. If $u_t>2C$, choose
\[
 r_t=R(2C/u_t)^{1/p}.
\]
Then $1\le r_t<R$ because $u_t\le M$. As $\|f_t\|_1=1$, the mass contribution to the inequality after multiplication by $M$ is exactly $u_t/2$. Rearranging leaves
\[
 u_t-u_{t+1}\ge\frac{u_t}{2Cr_t^2}
 =\frac{u_t^{1+2/p}}{2C(2C)^{2/p} R^2}.
\]
The numerator grows superlinearly with the concentration. This compensates for the size of the starting value.

\section{Summing without a volume loss}
Write $a=2/p$ and $c_0=(2C)^{-1-a}$. Since $u_t$ is nonincreasing and positive, whenever $u_t>2C$,
\begin{align*}
 u_{t+1}^{-a}-u_t^{-a}
 &=a\int_{u_{t+1}}^{u_t}s^{-a-1}\,ds\\
 &\ge a u_t^{-a-1}(u_t-u_{t+1})\\
 &\ge ac_0/R^2.
\end{align*}
The left side telescopes and $u_t^{-a}\le1$. It follows that after at most $t_0=\lceil R^2/(ac_0)\rceil+1$ steps we have $u_{t_0}\le 2C$ uniformly in the initial point.

\fig{\begin{tikzpicture}[scale=.88]
\draw[->] (0,0)--(8,0) node[below] {$t/R^2$};
\draw[->] (0,0)--(0,4.2);
\node[right] at (0,4.1) {$u_t^{-a}$};
\draw[dashed,navy] (0,2.3) node[left] {$\scriptstyle(2C)^{-a}$}--(7.6,2.3);
\draw[thick,sea] (0,.16)--(4,2.3);
\draw[very thick,rust] (0,.16) .. controls (1,1.7) and (2,2.7) .. (3,3.1) .. controls (5,3.8) and (6,3.8) .. (7.5,3.8);
\end{tikzpicture}}{The green line illustrates the lower bound on the transformed concentration up to its first threshold crossing. The orange trajectory is schematic.}

\section{Contraction after smoothing}
Let $h=f_{t_0}-1/M$. Its mean is zero and
\[
 M\|h\|_2^2=u_{t_0}-1\le 2C-1.
\]
After another $j$ steps,
\begin{align*}
 \|P^{t_0+j}(x,\cdot)-\pi\|_{\tv}
 &\le \tfrac12\sqrt M\|P^j h\|_2\\
 &\le \tfrac12\sqrt{2C-1}\,e^{-\gamma j}.
\end{align*}
This holds for every $x$, with the same $t_0,C$. Taking
\[
 j=\left\lceil\gamma^{-1}\log\frac{\sqrt{2C}}{2\eps}\right\rceil
\]
and using $R\asymp D$ gives the upper bound of Theorem~\ref{th:main}. The earlier coordinate argument proves the lower bound for large $D$. For the remaining bounded widths the initial distance is $1-1/M\ge1/2$. This suffices for the fixed-threshold lower bound and completes the proof.

The estimate also implies the useful return probability bound
\[
 \max_x P^{2t_0}(x,x)\le 2C/M.
\]
Indeed symmetry makes this diagonal entry equal to $\sum_y P^{t_0}(x,y)^2$. It will transfer directly to the original rejection walk.

\chapter{Removing the extra holding}
\section{Why the lower spectral edge matters}
An alternating eigenfunction can have small mean yet survive many iterations if the corresponding eigenvalue lies close to $-1$. The gap $1-\lambda_2(K)$ alone would miss this phenomenon. For a fiber with two states and a single unit direction, rejection already produces a loop at each state. In a large fiber, loops may occur on a small part of the boundary. We have to show that even there the damping of an alternating mode is fast enough.

Consider the signless quadratic form
\[
 \mathcal S(f)=\langle f,(I+K)f\rangle
 =\tfrac12\sum_{x,y} K(x,y)(f(x)+f(y))^2.
\]
An off-diagonal edge contributes its transition probability times the squared sum. At a loop the contribution is $2K(x,x)f(x)^2$. The latter term controls the boundary value needed for a one-dimensional telescoping argument.

\section{Chains along a direction}
Fix one $g\in B$. Decompose the states into maximal strings
\[
 v_1,v_2,\ldots,v_l,\qquad v_{j+1}=v_j+g.
\]
Each string belongs to a coset of $\Z g$. The allowable integer coefficients form an interval by the coordinate inequalities. A nonzero integer coordinate of $g$ gives $l\le D+1$. A singleton is allowed. At $v_1$ the proposal $-g$ fails, so $K(v_1,v_1)\ge1/(2s)$.

For $a_j=(-1)^{j-1}f(v_j)$,
\[
 a_j=a_1+\sum_{i=1}^{j-1}(a_{i+1}-a_i).
\]
Cauchy--Schwarz, followed by summation in $j$, gives
\[
 \sum_{j=1}^l f(v_j)^2\le
 l^2\left[f(v_1)^2+\sum_{i<l}(f(v_i)+f(v_{i+1}))^2\right].
\]
Distinct strings share no vertices and none of these edges. Summing and comparing with $\mathcal S$ yields
\[
 \|f\|_2^2\le2s(D+1)^2\mathcal S(f).
\]
In particular $1+\lambda_{\min}(K)\gtrsim D^{-2}$. Together with $1-\lambda_2(K)=2\gamma$ this proves the desired absolute gap estimate.

\section{A diagonal comparison}
A second obstacle is removing the factor $\sqrt M$ for $K$. Its one-step dissipation need not dominate the form of $I-K$. Use instead the symmetric matrix
\[
 T_-=(I-K)/2.
\]
It has possibly negative entries, but entrywise $|T_-|\le P$. Expanding a product along paths gives $|T_-^j(x,y)|\le P^j(x,y)$.

For $-1\le z\le1$,
\[
 z^{2j}\le\left(\frac{1+z}2\right)^j
          +\left(\frac{1-z}2\right)^j.
\]
Indeed $z^2\le (1+|z|)/2$. By applying the scalar inequality in an orthonormal eigenbasis, the matrix $P^j+T_-^j-K^{2j}$ is positive semidefinite. In particular,
\[
 K^{2j}(x,x)\le P^j(x,x)+T_-^j(x,x)\le 2P^j(x,x).
\]
The first inequality is required only on the diagonal. Positive semidefinite order alone would not imply a comparison of all the individual entries.

\section{Finishing the rejection theorem}
Take $j=2t_0$ in the last estimate. By the diagonal bound for $P$,
\[
 M\sum_y K^j(x,y)^2=MK^{2j}(x,x)\le4C.
\]
Applying absolute spectral contraction on the mean-zero subspace now gives
\[
 d_K(j+u)\le\tfrac12\sqrt{4C-1}\,\rho(K)^u.
\]
The lower bound follows by applying the eigenfunction argument to an eigenvalue of modulus $\rho(K)$. This proves Theorem~\ref{th:raw}. In particular, every connected finite fiber is aperiodic for this rejection rule.

If direction $g$ has fixed weight $p_g>0$, set $p_*= \min_g p_g$. The off-diagonal weights of $P$ are bounded below by $p_*/4$. The energy comparison in the path proof and the string bound at a rejected endpoint therefore change only by fixed factors. Symmetry, positivity of the lazy spectrum and the diagonal comparison are unchanged. This proves the weighted assertion.

\tab{\begin{tabular}{lll}\toprule
Step&Lazy walk&Rejection walk\\\midrule
Gap at $+1$&global variance&affine identity\\
Gap at $-1$&automatic&alternating strings\\
Initial smoothing&local variance&diagonal bound\\
Final decay&$1-\gamma$&$\rho(K)$\\
\bottomrule\end{tabular}}{The rejection argument uses both ends of the spectrum.}

\chapter{A heat kernel interpretation}
\section{Checking the graph hypotheses}
We give the deduction of Corollary~\ref{co:heat}. In the weighted graph formulation take $\mu_{xy}=P(x,y)$, retaining loops. Each vertex has weight $\sum_y\mu_{xy}=1$. The measure of a ball is therefore exactly its cardinality. There are at most $2s$ distinct other neighbors. Every positive off-diagonal transition is $1/(4s)$, and every loop has weight at least $1/2$.

The two geometric estimates of Theorem~\ref{th:geo} give volume doubling and the scale-invariant ball Poincar\'e inequality. The factors of two used in summing over oriented or unoriented edges are constants. The counting measure means in that theorem are precisely the weighted graph means. Thus the two-sided Gaussian estimate of \cite{del} gives the corollary with constants controlled by the data in those hypotheses. Balls with radius at least $R$ already contain every vertex.

This route gives pointwise information beyond what is required for mixing. The direct proof in the preceding chapters gives the time bound without relying on the form in which an infinite-volume heat kernel result is stated.

\section{A second mixing argument}
For $t=R^2$ and every $x,y$, the Gaussian lower estimate implies
\[
 P^t(x,y)\ge\alpha/M
\]
for a fixed $0<\alpha<1$. In fact $V(x,R)=M$ and the exponent is at worst a fixed negative constant. With $\Pi(x,y)=1/M$, write
\[
 P^t=\alpha\Pi+(1-\alpha)S.
\]
The residual $S$ is stochastic and preserves $\pi$. Since $S\Pi=\Pi S=\Pi$, the distance after $j$ blocks is bounded by $(1-\alpha)^j$. This gives the same precision dependence as in Theorem~\ref{th:main}.

One may read this calculation as a coupling. At each block boundary toss a coin of success probability $\alpha$. On success give both walks a common uniform state. On failure use their respective rows of $S$. This construction certifies a rate of convergence. Implementing the coupling literally would require access to the very uniform sampler being studied.

\section{What remains uniform}
The proof gives uniform estimates over an entire class of right hand sides. It is useful to list the quantities that enter the comparison constants.

\tab{\begin{tabular}{p{.25\linewidth}p{.57\linewidth}}\toprule
Quantity&Origin\\\midrule
$L$&Largest displacement in one step.\\
$J_0$&Sum of the lengths of finitely many conformal primitive moves.\\
$T$&Longest selected witness for a start minimal at a displacement of size at most $1+2J_0$.\\
$C_U$&Multiplicity of rounded contractions.\\
$C_V$&Change from coordinate balls to graph balls.\\
$C_P$&Tube width, path length, proposal weights and covering constants.\\
\bottomrule\end{tabular}}{No right hand side occurs in the definitions of the uniform bounds. The minimal starts can live on several different fibers.}

For a universal list one could compute some witness paths by solving small fiber problems. The proof with minimal attainable starts is an existence argument. It gives no efficient enumeration of every minimal start or economical value of $T$. This is one reason to treat a theorem about orders separately from a prescription for choosing a burn-in length.
\section{Changing the move list}\label{sec:conseq}
The common quantity in Theorem~\ref{th:main} is geometric. The coordinate ranges are independent of the moves. Dividing the upper bound for either chain by the lower bound for the other proves the claim.

\section{The range of exponents}
To see the lower bound, select $q$ coordinate functionals whose restrictions to the real kernel form a dual basis. On any affine translate the resulting projection is injective. Each projected coordinate takes at most $D+1$ integer values, so
\[
 M\le (D+1)^q.
\]
For the upper bound take a simple path between the states achieving the largest coordinate difference. It has at most $M-1$ edges and each contributes at most $L$. Thus $D\le L(M-1)$.

Here and below a statement involving $q$ presupposes a nontrivial fiber, hence $q\ge1$. For a thin family a smaller dimension bound can sometimes be used. The same reasoning works with the dimension of the affine span of the integer states. Coordinate functionals can be chosen separately on each fiber, with no loss in the counting estimate.

Use $q$ independent pairs with equations
\[
 x_i+y_i=a_i-1,\quad 1\le i\le q.
\]
One move exchanges one unit within one pair. The values of $a_i$ belong to the right hand side. The matrix does not change. Directly,
\[
 M=\prod_i a_i,\qquad D=\max_i(a_i-1).
\]
For even $n$, take either $a_i=n$ for all $i$, or $a_1=n^q/2^{q-1}$ and $a_i=2$ for $i>1$. Both have $M=n^q$, with the full affine dimension $q$.

In the first case $D=n-1$ and in the second $D=n^q/2^{q-1}-1$. Substitution in Theorem~\ref{th:main} proves sharpness in Corollary~\ref{co:size}.
Intermediate powers also occur. Given $1/q\le\alpha<1$, let $M=2^j$, choose the largest exponent $\lceil\alpha j\rceil$, and split the remaining exponent as evenly as possible among the other $q-1$ pairs. For $q>1$ and large $j$ this gives time of order $M^{2\alpha}$.

\section{Expansion and rapid mixing}
Write $\rho$ for this eigenvalue modulus for the original kernel. The eigenvalues of $P$ and $K$ satisfy $\lambda_j(K)=2\lambda_j(P)-1$. Therefore
\[
 1-\rho\le 1-\lambda_2(K)=2\gamma\lesssim M^{-2/q}.
\]
Whenever the state counts are unbounded, this excludes expansion. It also excludes any common upper bound on $(1-\rho)^{-1}$ by a polynomial in $\log M$. For every fixed $j$,
\[
 \lim_{M\to\infty}\frac{M^{2/q}}{(1+\log M)^j}=\infty.
\]
These negative conclusions already follow from the upper bound on the gap. The estimate of the negative spectrum is needed for a matching positive assertion about convergence of $K$.

\section{Excluding cutoff}
Here is a direct argument. At a point of largest absolute value of a normalized second eigenfunction,
\[
 d_P(t)\ge \tfrac12(1-\gamma)^t.
\]
For large widths, $\gamma\le C/D^2\le1/2$. At time $2\mix(1/4)$ the right hand side is bounded below by a positive constant independent of the fiber since $\mix(1/4)\le C'D^2$. Choose $a$ below this constant and below $1/4$. The ratio at thresholds $a,1/4$ then exceeds two. The argument for $K$ uses its positive slow mode.

\chapter{Dilation and counting}
\section{Feasible residue classes}
Let $\mathcal P=\{u\ge0:Au=b_0\}$ have dimension $r>0$ and be bounded. All vertices are rational since the defining data are integral. Choose $r+1$ affinely independent vertices $v_0,\ldots,v_r$ and an integer $h>0$ clearing all their denominators. Then
\[
 w_i=hv_i\in F_{hb_0},\qquad 0\le i\le r.
\]
The rational vertices need not all be integer points at unit scale. We handle all feasible dilations with the same argument.

For each residue class $a$ modulo $h$ containing a positive feasible integer, take its smallest such value $n_a$. Fix $z_a\in F_{n_a b_0}$. For any feasible $N$ in this class there is a nonnegative integer $j$ with
\[
 N=n_a+jh.
\]
Every combination of $j$ of the $w_i$, allowing repetition, added to $z_a$ belongs to $F_{Nb_0}$. This construction is purely arithmetic. It does not appeal to the existence of paths in the smaller fibers used to make the sum.

\section{Counting a simplex of states}
For nonnegative integers $k_i$ with sum $j$, define
\[
 z(k)=z_a+\sum_{i=0}^r k_i w_i.
\]
If $z(k)=z(l)$, subtract the two expressions and eliminate the coefficient of $w_0$. This gives
\[
 \sum_{i=1}^r(k_i-l_i)(w_i-w_0)=0.
\]
Affine independence forces equality of every coefficient. Thus the displayed states are distinct and
\[
 M_N\ge\binom{j+r}{r}.
\]
For large feasible $N$, the finitely many offsets $n_a$ are bounded independently of $N$. Hence $M_N\gtrsim N^r$. Also $z_a+jw_0$ and $z_a+jw_1$ are separated by $j\norm{w_1-w_0}$, giving $D_N\gtrsim N$.

In the other direction $D_N\le N\D_\infty(\mathcal P)$, and projection onto $r$ independent coordinates of the direction space bounds $M_N$ by $(1+D_N)^r$. This proves both orders, including the claims for nonintegral vertices. If $r=0$, every feasible dilation has one state. An empty real slice gives no positive feasible dilation.

\section{Beyond a ray}
A right hand side may admit a growing translated copy of a fixed slice without being proportional to it. Suppose
\[
 b_j=j b_0+c_j,\qquad c_j\in A\N^m.
\]
Whenever $F_{jb_0}$ is feasible, fix $y_j\in F_{c_j}$. The translation $x\mapsto x+y_j$ is injective and preserves all coordinate differences. Hence
\[
 D_{b_j}\ge D_{jb_0}.
\]
When $F_{b_0}$ is nonempty and the real slice has positive dimension, the right hand side is at least a constant times $j$ for large $j$. No support restriction on $y_j$ is used.

An upper bound needs additional information. For the constraints $x_1+x_2=j$, $x_3+x_4=j^3$, the first pair supplies a copy of a growing interval. The second forces time of order $j^6$. An embedded subfamily supplies a lower bound through its width, but it need not see the longest direction.

\chapter{Cell bounds and connecting moves}
\section{Two margins}
We prove Corollary~\ref{co:two}. Take $N$ labeled positions. Assign each a row label with the prescribed multiplicities. Independently choose an assignment of column labels with the given multiplicities. Counting label pairs gives an integer table. Conversely any table can be expanded into such a list.

For a fixed cell $(i,j)$ write $A_i$ for the positions assigned row $i$ and $C_j$ for the positions assigned column $j$. Then
\[
 x_{ij}=|A_i\cap C_j|.
\]
The largest intersection occurs by nesting the smaller set inside the larger. The smallest occurs by using opposite ends of the ordered positions. In both cases complete the remaining labels independently. Thus
\begin{align*}
 u_{ij}&=\min(r_i,c_j),\\
 l_{ij}&=\max(0,r_i+c_j-N),\\
 u_{ij}-l_{ij}&=\min(r_i,c_j,N-r_i,N-c_j).
\end{align*}
This proof handles zero margins as well. There is no obstacle to completion because all cells are allowed.

\section{Maximizing the width}
For any nonnegative vector $v$ of total $N$ with largest entry $v_*$,
\[
 \max_i\min(v_i,N-v_i)=\min(v_*,N-v_*).
\]
If $v_*\le N/2$ the left hand side is simply the maximum entry. If $v_*>N/2$, every other entry is bounded by their sum $N-v_*$. Thus a largest entry attains the displayed maximum in both cases.

Apply this identity to the two margins separately. The row and column can be selected independently, so taking both at maxima gives exactly the width $W$ of Corollary~\ref{co:two}.

For example let $r=(11,4,1)$ and $c=(9,5,2)$. The lower and upper endpoint matrices are
\[
 l=\begin{pmatrix}4&0&0\\0&0&0\\0&0&0\end{pmatrix},
 \quad
 u=\begin{pmatrix}9&5&2\\4&4&2\\1&1&1\end{pmatrix}.
\]
The width is five. Neither matrix is itself a feasible table. Each entry records the answer to a separate optimization problem.

\section{A monotone path for rectangles}
Let $x,y$ have the same margins. If they differ, choose a row $i$ in which $x_{ij}>y_{ij}$ for some $j$ and $x_{il}<y_{il}$ for some $l$. Column $l$ then has another row $k$ with $x_{kl}>y_{kl}$. Perform the switch
\[
 \begin{array}{c|rr}
   &j&l\\\hline
 i&-1&+1\\
 k&+1&-1
 \end{array}
\]
The two decreased entries are positive. Three cells move one unit toward their targets. The fourth can increase its distance by at most one. Consequently the total one-norm distance to $y$ drops by at least two. Repetition must terminate at $y$.

Every move changes a cell by at most one. For this graph one obtains directly
\[
 D\le R\le IJ D/2.
\]
Connectivity and the exact range formula prove Corollary~\ref{co:two}. The elementary distance argument is useful for comparing the graph diameter in \cite{ds} with the coordinate scale of our theorem. A four-cycle need not exist inside an arbitrary prescribed support, which is why the argument used unrestricted cells.

\section{One-way margins in several dimensions}
Suppose there are $k$ axes. For a prescribed cell let $m_1,\ldots,m_k$ be the multiplicities of its labels. Expanding an array into $N$ labeled positions gives $k$ subsets of sizes $m_j$. We claim the range is
\[
 \left[\Big(\sum_{j=1}^k m_j-(k-1)N\Big)_+,\ \min_j m_j\right].
\]
The nested arrangement attains the upper endpoint. For the lower endpoint, the complement of the intersection is the union of $k$ complements with lengths $N-m_j$. Their union has size at most
\[
 \min\{N,\sum_j(N-m_j)\}.
\]
Place intervals of those lengths successively on a cyclic list of $N$ positions, starting each interval immediately after the preceding one. Each has length at most $N$ and visits that many distinct positions. Their union attains the bound, whether or not the cursor makes a complete turn. Complete the other labels on each axis arbitrarily. When $N=0$ the assertion is immediate.

At $k=3$ this proves the range formula of Corollary~\ref{co:three}. The cyclic construction is for one chosen cell only. It requires no assertion that a single arrangement optimizes all cells.

\section{Exchanging labels}
To prove connectivity, expand two tables with the same one-way margins into ordered lists of $N$ labeled tuples. In coordinate one, use a permutation of the positions to match the first list to the second in that coordinate. Implement it by transpositions. Such a transposition changes only the labels of that coordinate in two tuples. It preserves the remaining coordinates at their positions.

Proceed through all axes. Every transposition induces a legal table move of the form
\[
 e_{u'}+e_{v'}-e_u-e_v,
\]
where $u',v'$ exchange a single label between $u,v$. Both old tuples were present. A transposition that leaves the table unchanged can be dropped from the projected path. The final ordered lists agree, so the tables do as well. This proves Corollary~\ref{co:three}.

The positions have disappeared from the final chain. Its proposals are indexed by the finite set of possible changes of types, independently of the number of pairs realizing a particular change at the current state. This is the step at which a walk on labeled assignments and a walk uniform on tables separate.

\section{Fixed two-way margins in three dimensions}
For the difference of two tables with the same two-way margins, every line sum is zero. Choose arbitrary entries $u_{ijk}$ for $i<I,j<J,k<K$. The array
\[
 \sum_{i<I,j<J,k<K}u_{ijk}
 (e_i-e_I)\otimes(e_j-e_J)\otimes(e_k-e_K)
\]
has exactly those entries and zero line sums. Uniqueness follows by solving first for entries with one final index, then two, then three. Thus the kernel dimension is $(I-1)(J-1)(K-1)$.

The tensor differences form a lattice basis. The argument does not show that individual tensor steps connect a nonnegative fiber. An integer linear combination may pass through negative intermediate values. To apply the time estimate choose a Markov basis or prove connectivity for the particular right hand sides. For a strictly positive real solution the affine dimension is the kernel dimension, and the dilation argument yields the exponents in Chapter~6.

A useful exception is the $2\times2\times2$ case. The lattice kernel has one generator with entries $\pm1$ and the nonnegative coefficient interval contains all intervening integers. Here the single signed direction does connect every feasible fiber.

\section{An exact recursion for line sums}
There is a finite width computation even without a simple cell formula. Write the $K$ layers as matrices $X^{(j)}$. Their row and column sums are prescribed, as is their matrix sum $S$. Let $\mathcal L_j$ be the list of nonnegative integer layers with those layer margins. For a chosen cell $(a,b,k_0)$ define
\[
 w_j(X)=\mathbf1_{j=k_0} X_{ab}.
\]
Let $U_j(T)$ be the maximum total reward from layers $j$ through $K$ with residual sum $T$. Use $U_{K+1}(0)=0$ and $U_{K+1}(T)=-\infty$ otherwise. Then
\[
 U_j(T)=\max_{X\in\mathcal L_j,\ X\le T}
 \{w_j(X)+U_{j+1}(T-X)\}.
\]
Every completion has one first layer and a residual completion, which proves this identity by induction. Replacing maximum by minimum and the impossible value by $+\infty$ gives the lower endpoint. The difference at $j=1,T=S$ yields the chosen cell width. Maximizing over cells computes $D$.

This can involve an enormous number of residual matrices. It is a characterization of the geometric input, without a claim of practical efficiency for large margins.

\chapter{The balanced four-factor fiber}
\section{The three-factor comparison}
For three factors the balanced design has just the constant and the triple product in its Walsh expansion. Thus the counts are constant on each sign class of the triple product. The two values add to $\lambda$ by any pair margin. Their difference changes by two when a unit is transferred from one group to the other, giving exactly the path of Chapter~7.

\section{Five free characters}
We prove Theorem~\ref{th:oa}. For $s\in\{-1,1\}^4$ let $p=s_1s_2s_3s_4$ and put
\[
 u=p(1,s_1,s_2,s_3,s_4).
\]
The product of the five coordinates is one. The map is injective because its first entry determines $p$ and hence every $s_i$. Thus it indexes all sixteen five-sign vectors of positive product.

Let $U$ be the matrix whose rows are these $u$. Its five columns are the fourth-order Walsh character and the four third-order characters. Together with the constant, the four main effects and the six pair effects they form an orthogonal basis of $\R^{16}$, each column having square norm sixteen. Indeed the product of two different characters is a nonconstant character, whose sum vanishes by changing a single sign.

Write $t=\lambda/2$. The real solutions of the balance equations are exactly
\[
 x_u=(t+u\cdot z)/2,\qquad z\in\R^5.
\]
The average entry $t/2$ is $4\lambda/16$. All remaining freedom lies in the five columns of $U$.

\section{The lattice coset}
\begin{lemma}
The sixteen entries are integers precisely when
\[
 t+\sum_i z_i\in2\Z
\]
and all $z_i$ are integers or all are half-integers in $\Z+1/2$. The first case occurs for even $\lambda$, the second for odd $\lambda$.
\end{lemma}
\begin{proof}
Changing two signs of a row gives another row. The difference of the two corresponding entries is $u_i z_i+u_j z_j$. All four sign choices at the specified positions are possible. We obtain $z_i+z_j,z_i-z_j\in\Z$ for each pair. Therefore $2z_i\in\Z$ and their fractional parts agree. The all-positive row gives the displayed parity constraint. Conversely any allowed row can be reached by changing pairs of signs, and the differences just computed are integral. Finally five half-integers sum to a half-integer while five integers sum to an integer.
\end{proof}

There are in fact two parity choices within each of the two types. For a given $t$ the displayed congruence selects one. Ignoring this distinction in the reduction algorithm would allow terminal points that cannot be joined by the proposed moves.

\section{The boundary in five coordinates}
Put
\[
 S=\sum_i |z_i|,\qquad a=\min_i |z_i|,\qquad
 h(z)=S-2a\, \mathbf1_{\prod_i z_i>0}.
\]
The smallest possible value of $u\cdot z$ is $-h(z)$. To make every contribution negative one chooses the signs opposite to those of $z$. If the resulting product is negative, the least expensive correction reverses a coordinate of smallest absolute value. A zero coordinate permits a free sign choice. It follows that
\[
 x\ge0\quad\Longleftrightarrow\quad h(z)\le t.
\]
Since $a\le S/5$, this implies $S\le5t/3$.

\fig{\begin{tikzpicture}[scale=.82]
\foreach \i/\h in {0/3,1/2,2/1,3/1.5,4/2.5}{
\fill[sea!55] (1.4*\i,0) rectangle ++(.82,\h);
\node[below] at (1.4*\i+.41,0) {$|z_{\the\numexpr\i+1\relax}|$};}
\draw[rust,very thick] (2.8,1)--(3.62,1);
\draw[rust,->] (4,3.5)--(3.25,1.15);
\node at (4.3,3.95) {least sign penalty};
\end{tikzpicture}}{The parity restriction may require one sign to agree with the coordinate. Its extra cost in the dot product is twice the shortest bar.}

\section{Exact extrema}
Each count obeys
\[
 x_u\le(t+S)/2\le4t/3.
\]
Half-integer coordinates have $S\ge5/2$, so $h\ge3/2$ and the case $\lambda=1$ is impossible.

Let $m_0=\lfloor4t/3\rfloor$, $b=m_0-t$ and $a_0=4t-3m_0$. For integer or half-integer $t\ge1$ one has $b\ge0$. This follows immediately for $t\ge3$ from the floor bound and by inspection for $1,3/2,2,5/2$. Consider
\[
 z=(b+a_0,b,b,b,b).
\]
The coordinate sum is $5b+a_0=2m_0-t$. Thus the all-positive cell equals $m_0$ and the integrality conditions hold. When $b>0$, $h=3b+a_0=t$. When $b=0$ the same equality follows from $a_0=t$. A minimum cell is zero.

Even sign reversals act transitively on the sixteen indices and preserve the solution set. They therefore transfer this zero to the originally maximizing cell in a second table. Its width equals $m_0$, proving
\[
 D=\lfloor 4t/3\rfloor=\lfloor2\lambda/3\rfloor.
\]

\section{Twenty directions}
In the $z$ coordinates take
\[
 e_i+e_j,\quad e_i-e_j,\qquad 1\le i<j\le5.
\]
In counts these give $(U_i+U_j)/2$ or $(U_i-U_j)/2$ for columns $U_i,U_j$. Each ordered pair of signs occurs four times, so every count displacement has four entries $+1$, four entries $-1$ and eight zeros. This is a degree-four squarefree move. Orthogonality makes the twenty directions distinct up to sign.

Each step changes two coordinates by units, with any combination of signs. It preserves the congruence $t+\sum z_i\in2\Z$. To prove connectivity we reduce every vector to a small central set. The quantity $h$ need only stay below $t$. It may stay constant even when the vector moves toward the center.

\tab{\begin{tabular}{lll}\toprule
Class&terminal vectors&connection\\\midrule
Integral, $t$ even&zero&trivial\\
Integral, $t$ odd&$\pm e_i$&change axis\\
Half-integral&$|z_i|=1/2$&flip two signs\\
\bottomrule\end{tabular}}{The parity condition specifies the terminal class. In the last row it specifies the parity of the number of minus signs.}

\section{Reduction on the integral coset}
If at least two coordinates are nonzero, shrink two of them by one in absolute value. This lowers $S$ by two. As long as no coordinate vanishes, the sign product is unchanged and the minimum decreases by at most one. The possible loss of the correction $2a$ is therefore at most two. If a coordinate becomes zero, the old minimum was at most one and the same bound holds. Thus $h$ never increases.

If only one coordinate of magnitude $j\ge2$ remains, move to magnitudes $(j-1,1,0,0,0)$ in suitable order. The intermediate $h$ equals $j$. Now shrink both nonzero coordinates, leaving magnitude $j-2$ on the original axis. Repeat until reaching zero or a signed unit vector.

Two signed unit vectors on different axes are adjacent. Opposite unit vectors on one axis are joined in two steps through another axis. All these states satisfy $h\le1\le t$ and the same congruence when they occur. This connects the terminal set and hence the integral class.

\section{Reduction on the half-integral coset}
If two magnitudes are at least $3/2$, shrink both toward zero by one. Their signs remain fixed. The previous $S$ and $a$ estimate still applies. If only one magnitude is at least $3/2$, shrink it by one and reverse the sign of a coordinate of magnitude $1/2$. This reduces $S$ by one and costs at most one in the correction term. Thus the path remains feasible.

After finitely many such steps, every magnitude is $1/2$. Let $j$ be the number of minus signs. The coordinate sum is $5/2-j$, so the parity condition fixes $j$ modulo two. Any two terminal vectors differ in an even number of signs. Flip pairs of differing signs until the vectors agree. Both the sum of magnitudes and the sign product stay fixed, so $h$ is constant.

Combining the two classes proves connectivity for every feasible balanced right hand side. Theorem~\ref{th:main} now gives the asserted time. This argument uses the equal prescribed pair counts at the very first step, in writing the solution as a constant vector plus the five characters. It does not establish the same reduction on an arbitrary translate of their span.

\chapter{Residual capacities and cycles}
\section{Lifting a network to a fiber}
Let $B_G$ denote the signed vertex-arc incidence matrix, with the tail positive. Subtract lower bounds and introduce complementary capacities.
\[
 y=x-l,\quad s=u-x,\quad
 B_G y=b-B_G l,\quad y+s=u-l.
\]
The last two equations have a fixed coefficient matrix. A change $h$ of the original flow lifts to $(h,-h)$, preserving the maximum norm. The choice of lower bounds has no effect on differences.

For every simple undirected cycle choose a traversal and write $h_e=+1$ if arc $e$ is used forward, $-1$ if backward, and zero otherwise. Each vertex has one incoming and one outgoing traversal, so $B_G h=0$. The proposed updates of $y,s$ retain their sum. A failed bound check is precisely a negative coordinate of the lifted state.

\section{Conformal cycle decomposition}
Take the difference $z=x'-x$ of feasible integer flows. For each arc with $z_e>0$ create $z_e$ copies in the given orientation. For negative $z_e$ create $-z_e$ copies reversed. Every vertex has equal indegree and outdegree. If any edges remain, follow unused edges until a vertex repeats. The portion between its first and next visits contains a directed simple cycle, by stopping at the first repetition.

Remove that cycle and repeat. Removal preserves balance and decreases the number of copies. Since one original arc has copies of only one sign, a two-edge cycle must use two distinct original arcs. Each step moves the original flow toward its target on every used coordinate. Consequently every intermediate state satisfies all lower and upper bounds.

This proves connectivity and gives
\[
 \norm{x'-x}\le d(x,x')\le\tfrac12\|x'-x\|_1.
\]
For an allowed-cell bipartite support, orient edges from rows to columns and use nonnegative flows with supply equal to row sums and demand equal to column sums. An upper bound of $N$ on each edge changes no feasible state. The same argument proves the support claim in Chapter~5.

\section{An exact width formula}
Choose a feasible base flow $x$. Give each original arc $a$ two residual arcs with capacities $u_a-x_a$ forward and $x_a-l_a$ backward. For an arc $e=(v,w)$ delete both of its residual copies. In the remaining network write $F_e(i,j)$ for the maximum flow from $i$ to $j$.

\begin{proposition}
The width of arc $e$ is
\begin{align*}
 w_e={}&\min\{u_e-x_e,F_e(w,v)\}\\
       &+\min\{x_e-l_e,F_e(v,w)\}.
\end{align*}
\end{proposition}
\begin{proof}
Increasing $e$ by $a$ units requires a compensating flow of $a$ units from $w$ to $v$ in the remaining residual graph. Indeed the difference of two feasible flows, with that arc removed, provides exactly such a residual flow. Conversely any such compensation plus the increase on $e$ gives a circulation. On each other arc the net of its two residual flows stays in the allowable interval. Integral capacities permit an integral compensation at every integer value up to the maximum, by augmentation or truncation of a path decomposition. The decrease is identical with $v,w$ interchanged. Add the two ranges around $x_e$.
\end{proof}

\section{Cut certificates}
For clarity, the maximum in the preceding proof is over ordinary single-commodity flows. A cut separating the residual source $i$ from its sink $j$ bounds every feasible value by the sum of its outward capacities. Starting at zero, augment along a residual path by its integral bottleneck while any path remains. Each augmentation increases the value by at least one and the capacity out of the source is finite.

At termination let $S$ be the vertices reachable from $i$ by positive residual capacity. Then $j\notin S$. Every forward arc across the cut is saturated and each opposite arc has zero flow, because its reverse would be available. The achieved value equals the cut capacity. This proves the min-cut assertion used by the formula without requiring any assumption of real-to-integral rounding.

Computing both extrema for each labeled arc requires at most $2|E|$ such optimizations once a feasible base flow is known. One can also check feasibility by subtracting lower bounds, connecting a new source to positive supplies and negative supplies to a new sink, and asking for saturation of the added arcs when total supply vanishes. On an infeasible instance there is no sampling law to normalize.

Together the lift, connectivity and the cut formula prove Corollary~\ref{co:flow}.

\section{The slack map for general inequalities}
For $S_h$ in Chapter~8 the lift $\iota(x)=(x,h-Cx)$ determines the entire state. For any two points,
\[
 \norm{\iota(x)-\iota(y)}
 =\max\{\norm{x-y},\norm{C(x-y)}\}.
\]
Using the maximum absolute row sum to bound the last term gives the stated width comparison. Projection of a move in the kernel of $[C\ I_p]$ is injective because the slack component must equal $-Cg$ for original component $g$. Rejection agrees exactly on the two spaces.

Consider, for example, the fixed knapsack
\[
 S_H=\{x\in\N^m:\sum_i a_ix_i\le H\}
\]
with positive integer weights. The single-coordinate moves $\pm e_i$ connect every fiber after lifting. To reach zero one simply removes items. The coordinate extrema are zero and $\lfloor H/a_i\rfloor$. Consequently
\[
 D_{\mathrm{original}}=\lfloor H/\min_i a_i\rfloor.
\]
With $m$ and the weights fixed, the uniform item-count walk takes order $H^2$ proposals. Sampling labeled subsets with binary item indicators is a different family when the number of items grows.

\chapter{An interval benchmark}
\section{An exact eigenbasis}
For states $0,\ldots,n$ let $P$ choose a direction of length one, with the half-lazy rejection rule. For $0\le k\le n$ set
\[
 \theta_k=\frac{k\pi}{n+1},\qquad f_k(j)=\cos((j+1/2)\theta_k).
\]
The interior averaging rule gives
\[
 Pf_k(j)=\tfrac12(1+\cos\theta_k)f_k(j).
\]
At the left endpoint use $f_k(-1)=f_k(0)$ in the same recurrence. At the right endpoint use $f_k(n+1)=f_k(n)$, a consequence of $\sin((n+1)\theta_k)=0$. These identities encode the rejected proposals. The eigenvalues decrease strictly with $k$, so the $n+1$ functions form a basis by symmetry.

In particular
\[
 t_{\rm rel}=\frac2{1-\cos(\pi/(n+1))}
 \sim \frac4{\pi^2}n^2.
\]
This is a relaxation constant. Obtaining the mixing constant involves the remaining eigenfunctions as well as the slowest one.

\section{The profile from the exact sum}
Elementary summation of the geometric progression for the double angles shows $\sum_{j=0}^n f_k(j)^2=(n+1)/2$ for $k>0$. Thus the transition density with respect to uniform measure equals
\[
 (n+1)P^l(i,j)=1+2\sum_{k=1}^n
 \cos^{2l}(\theta_k/2) f_k(i) f_k(j).
\]
Fix $t>0$ and put $l=\lfloor n^2t\rfloor$. For fixed $k$ the multiplier tends to $e^{-\pi^2k^2t/4}$. The bound $\cos u\le e^{-u^2/2}$ on $[0,\pi/2]$ follows by integrating $\tan u\ge u$. Hence for $t$ bounded below by a positive number and sufficiently large $n$ the tail is bounded by a summable Gaussian sequence independent of the starting and ending points.

Writing $u_i=(i+1/2)/(n+1)$, we obtain convergence at the grid points, uniform in $i,j$, to
\[
 p_t(u,v)=1+2\sum_{k\ge1}e^{-\pi^2 k^2 t/4}
 \cos(k\pi u)\cos(k\pi v).
\]
Continuity and uniform approximation by finite sums justify passage to the Riemann integrals of absolute differences. The maximum over the dense grids then converges to the maximum over $[0,1]$.

\section{Why the endpoint is worst in the limit}
Put $g_t(v)=p_t(0,v)-1$, extended evenly and with period two. The angle addition identity gives
\[
 p_t(u,v)-1=\tfrac12(g_t(v-u)+g_t(v+u)).
\]
The integral of the absolute value on $[0,1]$ is bounded by the average of the two integrals of $|g_t|$ over the shifted intervals. By evenness the second interval $[u,1+u]$ can be reflected to $[-1-u,-u]$. Together with $[-u,1-u]$ these intervals cover one full period. This proves that $u=0$ attains the maximum.

Consequently the limiting distance is
\[
 d(t)=\int_0^1\left|\sum_{k\ge1}e^{-\pi^2 k^2t/4}
 \cos(k\pi v)\right|\,dv.
\]
For completeness, the period-two density $1+g_t$ is positive. It equals twice the periodization of the real Gaussian density $(\pi t)^{-1/2}e^{-v^2/t}$, as is seen by computing Fourier coefficients. It has a positive minimum at every positive time, so a fixed additional time strictly contracts any positive distance. The density concentrates near zero as $t$ decreases to zero and converges uniformly to one as $t$ grows. Thus $d(t)=1/4$ has a unique solution. Bracketing it by two times proves convergence of the rescaled mixing times. Only this chapter uses a profile calculation.

\section{Finite computations}
The companion program \texttt{check.py} computes the exact first crossing of the threshold without floating-point comparisons. At time $l$, store $a_{ij}=4^l P^l(i,j)$ as an integer. To advance one step, add twice the old entry and its two neighbors, copying an endpoint in place of a missing neighbor. Put $m=n+1$. The threshold test is
\[
 2\max_i\sum_j |ma_{ij}-4^l|\le m4^l.
\]

\tab{\begin{tabular}{rrrr}\toprule
$n$&$\mix(1/4)$&$t_{\rm rel}$&$\mix(1/4)/n^2$\\\midrule
1&1&2.000&1.0000\\
2&3&4.000&0.7500\\
4&9&10.472&0.5625\\
8&31&33.163&0.4844\\
16&110&117.461&0.4297\\
32&413&441.689&0.4033\\
\bottomrule\end{tabular}}{Exact proposal counts and rounded relaxation times. In a balanced two-by-two table $n$ is the common margin, half the total count.}

Even here, replacing the finite time by its leading asymptotic expression at small widths incurs visible error. The uniform theorem estimates the growth rate. It does not claim that substituting a limiting coefficient gives an upper bound for finite samples.

\chapter{Checks on small fibers}
\section{Testing the cell formula}
There are two distinct enumerations in the table check. The first loops over the six entries of a two-by-three table, retaining those with total at most four. It groups the results by ordered margins. The second takes margins from the resulting list and enumerates possible first rows using the column bounds. Once that row is fixed, the second is uniquely determined.

For total $j$, the possible margin pairs number
\[
 (j+1)\binom{j+2}{2}.
\]
All such pairs are feasible by the label construction. At totals zero through four the counts are $1,6,18,40,75$, respectively. The two enumerations agree on the state counts for all 140 pairs. For each pair the maximum of the three first-row widths agrees with the four-term formula of Corollary~\ref{co:two}. It suffices to take the first row since the second entries are the corresponding column sums minus those values.

These checks include zero margins, a single feasible table and heavily forced cells. The proof covers arbitrary sizes. The finite calculation is a check of conventions that often cause disagreements between implementations.

\section{A lattice check for balanced designs}
Use the integer vector $y=2z$ in the Walsh representation. Each coordinate satisfies $|y_i|\le\lambda$ because $S-2a\ge\max_i|z_i|$. The constraints reduce to
\begin{align*}
 y_i&\equiv\lambda \pmod 2,\\
 \lambda+\sum_i y_i&\equiv0\pmod4,\\
 \sum_i|y_i|-2\min_i|y_i|\mathbf1_{\prod_i y_i>0}&\le\lambda.
\end{align*}
Even when the product vanishes, the correction is zero. Starting from any retained vector, search the resulting finite set by adding $\pm2$ in two distinct coordinates. The all-positive cell is $(\lambda+\sum_i y_i)/4$.

\tab{\begin{tabular}{rrrr}\toprule
$\lambda$&runs&states&cell width\\\midrule
1&4&0&undefined\\
2&8&10&1\\
3&12&16&2\\
4&16&51&2\\
5&20&96&3\\
6&24&196&4\\
7&28&336&4\\
8&32&581&5\\
\bottomrule\end{tabular}}{The search visits every retained state at each feasible index. The count is before quotienting by permutations of factors or level reversals.}

\section{What makes a useful check}
The interval computation tests a transition matrix and all its starting points. The table computation tests a projection and the extrema of its image. The design computation tests a congruence class, a boundary inequality and connectivity. Their logical roles differ.

\begin{description}
\item[Time.] A first crossing must be compared with every earlier time or obtained by a monotone search. The program proceeds in increasing order from the identity kernel.
\item[Width.] Maximizing a cell over labeled assignments and taking the number of resulting tables are different operations. Both checks enumerate count vectors exactly once within each fiber.
\item[Connectivity.] Legal changes are tested against the complete set of retained states. The search uses both signs and includes no step of degree six.
\end{description}

Run \texttt{python3 check.py} in the source directory. No external package, seed or network access is required. All equality checks are integral. The trigonometric expression for the relaxation time is evaluated in floating point only for display. The loops over small sizes are intended for reproducibility and are not the algorithms used to prove the asymptotic estimates.

\chapter{Tests of the hypotheses}
\section{Changing the move list with the fiber}
Consider the same path states $0,\ldots,n$ with total $n$ in two variables. If the list includes all multiples $j(1,-1)$ for $1\le j\le n$, every pair of distinct states has transition probability $1/(4n)$. Write $M=n+1$ and $\Pi$ for uniform averaging. Then
\[
 P=(1-M/(4n))I+\frac M{4n}\Pi.
\]
Diagonalization, or direct multiplication, gives
\[
 d_P(t)=(1-1/M)(1-M/(4n))^t.
\]
The time at threshold $1/4$ is bounded independently of $n$. The coordinate width still equals $n$. The newly available long jumps violate the bounded-step assumption behind the coordinate variance lower bound.

Keeping a fixed short list and assigning a move a probability that tends to zero can have the opposite effect. On a product of two intervals, choosing one coordinate with probability $p_n$ slows its projected relaxation by $1/p_n$. A bound uniform over all choices of positive weights is therefore impossible.

\section{Choosing a legal neighbor}
Let $d_x$ be the degree in a connected graph with at least two vertices. A proposal uniform on the feasible neighbors has probabilities $q(x,y)=1/d_x$ on edges. Detailed balance instead holds for the probability proportional to $d_x$, since $d_xq(x,y)=1$ on each oriented edge.

To preserve uniform mass, accept the proposal with probability $\min(1,d_x/d_y)$. With half holding the off-diagonal weights become
\[
 \widehat P(x,y)=\frac1{2\max(d_x,d_y)}.
\]
The graph is unchanged and $1\le d_x\le2s$. These weights lie between $1/(4s)$ and $1/2$. The energy comparison, local variance proof and coordinate upper estimate on the gap carry over. The spectrum remains nonnegative. Consequently the same two-sided time estimate holds for this corrected feasible-neighbor walk with a fixed list.

This conclusion concerns the comparison of two kernels on one fixed family. The number of directions to test and the work needed to compute both degrees can matter substantially in a growing-dimensional implementation.

\section{Changing the target measure}
On the path $0,\ldots,n$ let a target have masses proportional to $2^{-j}$. Use the same lazy unit proposal, accepting decreases and accepting increases with probability $1/2$. From every positive interior point the drift toward zero is $1/8$. At $n$ it is $1/4$.

Run two chains with common increments, decrementing with probability $1/4$, incrementing with probability $1/8$, and otherwise staying put. Clip both results to the interval. The updates preserve order. Once the chain started from $n$ hits zero, all possible initial states have coalesced. If $T$ is that hitting time, summing the drift for the stopped process gives
\[
 0\le \mathbb E X_{t\wedge T}\le n-\tfrac18\mathbb E(t\wedge T).
\]
Thus $\mathbb E T\le8n$ and the coupling bound gives $\mix(1/4)\le32n$. Conversely a start at $n$ stays above $n/2$ for the first $\lfloor n/2\rfloor-1$ steps, while the stationary mass there tends to zero. Hence the order is $n$.

The example has exactly the same graph and width as the uniform interval. The difference occurs because one end carries exponentially little stationary mass. The two separated balls used for the variance lower bound no longer have comparable mass.

\section{A growing binary cube}
Take $q$ independent binary pairs with $x_i+y_i=1$, updated by choosing one pair uniformly and one sign uniformly after the extra hold. The state space is a $q$-dimensional cube in its reduced coordinates. Every original coordinate has width one. Each step flips a particular bit with probability $1/(4q)$.

A sign character of one bit is therefore an eigenfunction with eigenvalue $1-1/(2q)$. The eigenfunction lower bound gives a time at least of order $q$ at fixed precision. Thus even a width of one permits arbitrarily long mixing times when the matrix changes.

\tab{\begin{tabular}{>{\raggedright\arraybackslash}p{.38\linewidth}>{\raggedright\arraybackslash}p{.44\linewidth}}\toprule
Modification&Effect on the argument\\\midrule
All multiples allowed&One move can cross the width.\\
Vanishing move weights&The energy lower bound deteriorates.\\
Feasible neighbors only&Degree bias changes stationarity.\\
Geometric target&An extreme ball loses mass.\\
Growing binary cube&The constants depend on dimension.\\
\bottomrule\end{tabular}}{Each example changes a specific input of the theorem.}

\section{Choosing proposal weights}
Fix one fiber and a collection of move directions. Among probability vectors $p$ on these directions, consider the gap as a function of $p$. For each normalized mean-zero $f$, the Dirichlet form is linear in $p$. Its minimum over such functions is concave. If a symmetry group of the fiber acts transitively on the directions, averaging the weights over the group gives the uniform vector. Concavity and invariance then show that uniform weights maximize the gap.

\backmatter

\end{document}